\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[a4paper,headheight=14pt,margin=30mm,top=27.7mm,bottom=27.7mm,headsep=15pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\ol}{\overline}
\newcommand{\hZ}{\widehat{\Z}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Sing}{SS}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Aut}{Aut}
\hypersetup{
  pdftitle={Open homomorphisms of arithmetic fundamental groups of curves and function fields over finite fields},
  pdfauthor={Sihan Chen},
  pdfsubject={Anabelian geometry of curves and global function fields},
  pdfkeywords={Anabelian geometry, \'etale fundamental groups, open homomorphisms, hyperbolic curves, finite fields, global function fields, Jacobians, Frobenius}}
\title[Open homomorphisms over finite fields]{Open homomorphisms of arithmetic
  fundamental~groups of curves and
  function~fields~over~finite~fields}
\author{Sihan Chen}
\email{3565586261@qq.com}
\date{29 December 2026, revised 2 January 2027}

\begin{document}
\begin{abstract}
Let $U$ and $V$ be smooth geometrically connected hyperbolic
curves over possibly different finite fields. We prove that
generically \'etale morphisms $U\to V$ correspond bijectively
to continuous open homomorphisms of their arithmetic
fundamental groups, up to conjugation in the target.
For global function fields, the corresponding maps are
separable field embeddings in the opposite direction. We also
prove versions for maximal prosolvable quotients and for Galois
extensions of global function fields with solvably closed top fields.

An open homomorphism gives an inclusion of twisted Frobenius
spectra. Using equidistribution on the target Jacobian, we
construct a nonzero mixed moment. A calculation of characteristic
cycles then yields a lower bound for the number of distinct
effective divisor classes of a fixed degree in the image.
We extend Goel's interpolation method to symmetric powers to
recover a morphism on a cover of large gonality. Comparison
at two auxiliary primes determines the remaining component of
the degree map. Descent through finite covers recovers the
given homomorphism and determines the behavior at the boundary.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:statement}
A generically \'etale morphism between smooth curves over finite
fields induces an open homomorphism of \'etale fundamental groups.
For hyperbolic curves, Sa\"idi and Tamagawa asked whether every
such homomorphism arises from a unique morphism. We treat this
question and its function field analogue by a common argument.

For a geometrically connected curve $Z$ over a finite field or
its generic point, write $\Pi_Z=\pi_1^{\et}(Z)$ and let $\Delta_Z$
denote the geometric fundamental group. We omit base points.
Morphisms of curves are scheme morphisms and include the map
on constants. A smooth curve of genus $g$ with $r$ geometric
points removed from its smooth compactification is hyperbolic
if $2g-2+r>0$.

\begin{theorem}\label{thm:hom}
Let $U$ and $V$ be smooth geometrically connected hyperbolic curves over finite fields $k_X$ and $k_Y$. The natural map
\[
 \{\text{generically \'etale morphisms }U\longrightarrow V\}
 \longrightarrow
 \Hom_{\rm cont}^{\rm open}(\Pi_U,\Pi_V)/\Pi_V
\]
is bijective. The quotient is by conjugation in the target.
For a specified homomorphism the corresponding lift between
the universal profinite \'etale covers is unique subject to
equivariance, and is generically pro-\'etale.
\end{theorem}

\begin{theorem}\label{thm:bir}
Let $K_U,K_V$ be global function fields with absolute Galois groups $G_U,G_V$. The natural map
\[
       \{\text{separable embeddings }K_V\hookrightarrow K_U\}
        \longrightarrow \Hom_{\rm cont}^{\rm open}(G_U,G_V)/G_V
\]
is bijective. Each specified open homomorphism is induced by a unique extension of the corresponding embedding to the chosen separable closures.
\end{theorem}

\subsection*{Relation to earlier work}
Theorems~\ref{thm:hom} and~\ref{thm:bir} are the Hom
conjectures of Sa\"idi and Tamagawa \cite[Conjectures~2.1 and~2.2]{ST}. The corresponding isomorphism theorems are due
to Tamagawa \cite{Tam} for affine curves, Mochizuki \cite{M07}
for proper curves and Uchida \cite{U77} for global function
fields. Sa\"idi and Tamagawa proved birational Hom results for
rigid homomorphisms and for proper, inertia-rigid homomorphisms
\cite[Theorems~3.4 and 4.8]{ST11}. For proper curves, Creutz
and Voloch \cite[Theorem~1.2]{CV} relate well-behaved
homomorphisms to locally constant adelic points surviving
\'etale descent. In the present theorems the images of
decomposition groups, the behavior of inertia and the action
on constants are all unrestricted at the outset. In particular
Theorem~\ref{thm:bir} implies injectivity of every continuous
open homomorphism in that setting.

For number fields the Hom theorem follows from Hoshi's
cyclotomic criterion \cite{Hoshi} and the automatic compatibility
of \cite{OpenAI}. Tsujimura \cite[Theorems~2.7 and~3.5,
Remark~3.5.2]{Tsu} proves the birational Hom bijection in
characteristic zero and asks about positive characteristic.

Cornelissen, de Smit, Li, Marcolli and Smit
\cite{CdLMS} characterize global fields via isomorphisms of
Dirichlet character groups preserving $L$-series. For curves,
Booher and Voloch \cite[Theorem~2.5]{BV} recover effective
divisor counts from equality of twisted $L$-functions under
compatible isomorphisms of Jacobian point groups, and use
Zilber's theorem \cite{Zil} on the curve inside its abstract
Jacobian. For the extension to generalized Jacobians see
Booher--Voloch \cite{BV21} and Castle--Dan-Cohen--Hasson
\cite[Proposition~3.22 and Corollary~4.4]{CDH}. The latter
use preservation of the Abel image on geometric points, a
condition stronger than preservation over the ground field alone.

Goel \cite[Theorems~1.1 and 1.2]{GoelMeta}
gives a Jacobian proof of metabelian reconstruction announced
by Sa\"idi and Tamagawa \cite[\S5, Theorem~1(i)]{Tam21},
recovering Frobenius, Tate modules on abelian levels and
$L$-series. That theorem recovers the isomorphism class of a
global function field from its metabelian Galois group.
Theorem~\ref{thm:solvable} realizes a specified open
homomorphism on the full prosolvable tower.

\subsection*{Outline of the proof}
Write $X,Y$ for the smooth projective models
of $U,V$ and $K_U,K_V$ for their function fields. For a generic
point we take the full constant field, the algebraic closure
of the prime field in the function field.

We first recover the degree map away from the characteristic
$p$. The geometric fundamental group of an affine curve can
have a quotient $\Z_p$, so the $p$-component of degree requires
a separate argument. We compare twisted first cohomology on
the summands fixed by the $p$-component of Frobenius. Choosing
the coefficient prime separately for each eigenvalue gives
an inclusion of Frobenius spectra, with multiplicities, for
characters of order prime to $p$ over constant extensions of
degree prime to $p$.

To pass from spectral inclusion to a count of effective
divisor classes, we use Katz's equidistribution theorem on
the target Jacobian, as proved by Forey, Fres\'an and Kowalski
\cite[Chapter~11]{FFK}. A Fej\'er kernel yields a nonzero mixed
moment against an irreducible character whose restriction to
the center is nontrivial. The support
bound of Lemma~\ref{lem:balanced} and Fourier inversion then
give a lower bound for the number of distinct image classes
represented by effective divisors of a single degree
(Proposition~\ref{prop:short}).

Following Goel \cite{Goel,GoelPV}, we compare several
Frobenius translates and approximate the induced maps in a
lattice of homomorphisms. Proposition~\ref{prop:abel} treats
a symmetric power as source and allows the translations to
vary with the extension field. Comparing effective divisors
on the diagonal recovers the curve. Abelian covers raise
the gonality while preserving the ratio of the shifted
genera. We then compare morphisms at two primes to determine
the $p$-component of degree. Descent through the finite levels
of the target recovers the specified homomorphism, and covers
ramified at the boundary determine the missing points.

\section{Reductions and constants}\label{sec:reduction}

Given a continuous open homomorphism $\alpha:\Pi_U\to\Pi_V$, replace $V$ by the connected finite \'etale cover corresponding to its image, over the full constant field of the cover. The new function field is finite separable over the original one, and in the curve case the covering curve remains hyperbolic. We first prove existence for the resulting surjection when $Y$ has genus at least two. The remaining reductions, including uniqueness, are given at the end.

\subsection{Recognition of the constants}
Let $p_X,p_Y$ be the characteristics, and write
$q_X=p_X^{a_X}$ and $q_Y=p_Y^{a_Y}$ for the cardinalities of
the full constant fields. Use arithmetic Frobenius for the
degree maps $d_U,d_V$ to $\hZ$. Put
$\hZ^{(p')}=\prod_{r\ne p}\Z_r$ and denote projection to it
by a superscript $(p')$.

\begin{proposition}\label{prop:constants}
Suppose $\alpha:\Pi_U\to\Pi_V$ is surjective and the smooth
compactification $Y$ has genus $h\ge2$. Then $p_X=p_Y=p$ and
\[
  (d_V\circ\alpha)^{(p')}=(a_X/a_Y)d_U^{(p')},
                    \qquad a_X/a_Y\in p^\Z.
\]
\end{proposition}

Proposition~\ref{prop:nomix} will show that the $p$-component
of $d_V\alpha$ vanishes on $\Delta_U$. For the prime-to-$p$
components we use simultaneous Kummer classes, following
Uchida \cite[Proposition~1]{U81} and the refinement in
\cite[\S5]{OpenAI}. The following lemma imposes a congruence
on the auxiliary primes and allows the matching pair of
eigenvalues to vary with the place.

\begin{lemma}\label{lem:kummer}
Let $p$ be prime, $c_0=1+p$ if $p$ is odd and $c_0=5$ if
$p=2$. Let $(\lambda_i,\beta_i)_{1\le i\le d}$ be pairs of nonzero
algebraic numbers in a finite Galois extension $L$ of $\Q$.
Fix a place $w$ above $p$. Let $v\in\hZ$. Suppose that for
every sufficiently large rational prime $t$ with
$t\equiv c_0\bmod p^3$ and every embedding into $\ol{\Q}_t$
one has
\[
                      \lambda_i^v=\beta_i
\]
for some $i$, using continuous powers of local units. For
each $r\ne p$ there is an $i$ such that
\[
                    v_r D(\lambda_i)=D(\beta_i)
\]
simultaneously for all additive homomorphisms
$D:L^\times\to\Q$ invariant under the inertia
group at $w$ in $\Gal(L/\Q)$. The index may depend on $r$. Here $v_r$ denotes the component of $v$ in
$\Z_r$.
\end{lemma}

\begin{proof}
Fix $r\ne p$. Let $M$ be the group generated by the numbers
and their Galois conjugates, and use $M_\Q=M\otimes\Q$ in
additive notation. The $r$-power Kummer pairing gives
\[
 \Gal(\ol\Q/L(\mu_{r^\infty}))
                 \longrightarrow\Hom(M,\Z_r(1))
\]
with open image. Indeed $M$ is contained in a finitely generated
group of $S$-units of $L$, saturated in $L^\times$. The Kummer
sequence thus gives injectivity on $M\otimes\Q_r$ before
restriction to the cyclotomic extension. Explicitly the
$S$-unit group modulo $r^N$-th powers injects into
$L^\times/L^{\times r^N}$ by valuations off $S$.
Pass to the inverse limit, tensor with $\Q_r$ and restrict
to the span of $M$. In inflation-restriction the possible
kernel comes from $H^1(\Gal(L(\mu_{r^\infty})/L),\Q_r(1))$.
If $z$ is a cocycle on this abelian group and $\sigma$
has cyclotomic scalar $c\ne1$, comparison of $z(\sigma\tau)$
and $z(\tau\sigma)$ gives
$(c-1)z(\tau)=(\tau-1)z(\sigma)$. Thus $z$ is a coboundary. The image of the pairing is a closed $\Z_r$-submodule
of full rank, as claimed. We may restrict further to elements
fixing $\mu_{p^3}$ since this only costs finite index.

Choose $\sigma_0$ in inertia at the chosen prolongation of $w$
to $\ol\Q$ acting by $c_0$ on $\mu_{p^\infty}$, possible by
total ramification over $\Q_p$. It fixes $\mu_{r^\infty}$.
Write $\gamma=\sigma_0|_L$, $e=\operatorname{ord}(\gamma)$.
Vary $\tau$ in the subgroup just used in the Kummer pairing,
and put $\sigma=\tau\sigma_0$. Then $\sigma^e$ fixes
$L(\mu_{r^\infty})$ and its Kummer functional is
\[
     \kappa_{\sigma^e}(x)=
     \kappa_{\sigma_0^e}(x)+
       \kappa_\tau\big((1+\gamma+\cdots+\gamma^{e-1})x\big)
\]
in additive notation, by expanding the power and using
equivariance.

For each $N$, apply Chebotarev to the finite Galois extension
generated by $L$, $\mu_{p^3}$, $\mu_{r^N}$ and the
$r^N$-th roots of generators of $M$. Choose a sufficiently large
$t$ and a place over it with Frobenius the restriction of $\sigma$.
Then $t\equiv c_0\bmod p^3$ and $t\equiv1\bmod r^N$.
The residue field of $L$ at the resulting place has order $t^e$.
Taking $t$ outside the
finite set of places below $S$, the power residue map on $M$
$x\mapsto \bar x^{(t^e-1)/r^N}$ is exactly
$\kappa_{\sigma^e}$ modulo $r^N$, as is seen on an $r^N$-th
root. The embedding is the one induced by the chosen place.
We may reduce the local equality because the residue power
map is continuous and takes values in $\mu_{r^N}$, where
exponentiation by $v$ depends only on $v_r$.
The local equality therefore gives
$\kappa_{\sigma^e}(v_r\lambda_i-\beta_i)=0\bmod r^N$ for some
$i$. For fixed $\tau$, letting $N$ grow and choosing a repeated
index gives equality to zero in $\Z_r(1)$ for some $i$.

As $\tau$ varies, a finite union of proper affine hyperplanes
cannot contain an open lattice. For at least one $i$ the linear
part of the corresponding equation must vanish identically.
Thus $(1+\gamma+\cdots+\gamma^{e-1})(v_r\lambda_i-\beta_i)=0$
in $M\otimes\Q_r$. Applying any invariant $D$ and dividing by
$e$ proves the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:constants}]
Set $p=p_X$ temporarily. For $r\ne p$ any Frobenius-invariant
homomorphism $\Delta_U\to\Z_r$ is zero. In fact, at a geometric
puncture above a point of degree $d$ the tame pro-$r$ inertia
is acted on by $F_X^d$ up to conjugacy by the scalar $q_X^d$,
and wild inertia is pro-$p$. The homomorphism therefore kills
all inertia, including in the case of a generic point, where
one applies the argument to every closed point individually.
It factors through $T_rJ_X$, which has no eigenvalue one.
Hence $(d_V\circ\alpha)^{(p')}$
is $u d_U^{(p')}$ for $u\in(\hZ^{(p')})^\times$ by
surjectivity. We can make any connected finite \'etale
replacement on $V$ and take its inverse image subgroup on $U$.
If the full constant field degrees increase by factors $b_Y,b_X$
respectively, then $b_Y u'=b_X u$ on these components. This
follows by evaluating the old and the new degree formulas on a
lift of the new arithmetic Frobenius. The new exponents of the
characteristics are $b_Y a_Y$ and $b_X a_X$.
Consequently the desired formula for the new pair implies that
for the old one.

We first arrange that the target Jacobian has positive $p_Y$-rank.
For any prime $l\ne p_Y$ with $l+1\ge(p_Y-1)h$, Raynaud's
theorem \cite[Th\'eor\`eme 4.3.1]{Raynaud} gives a connected
geometric \'etale cyclic cover of $Y$ of degree $l$ whose new
Jacobian quotient is ordinary. The quotient has dimension
$(l-1)(h-1)>0$, so the covering curve has positive $p_Y$-rank.
Descend this cover over a finite extension of the constants and
make the corresponding replacement of $U,V$.

Retain the letters $X,Y,h$ for the new data.
There is a fixed $B$ such that for all large primes
$t\equiv c_0\bmod p^3$ the $p$-part of $\#\GL_{2h}(\F_t)$
divides $p^B$. Indeed the valuations of $t^i-1$ for $1\le i\le2h$
are bounded by the lifting-the-exponent formula and the chosen
congruence. In fact these valuations are $1+\operatorname{ord}_p(i)$
for odd $p$ and $2+\operatorname{ord}_2(i)$ for $p=2$. Extend the target constants by degree $p^B$,
taking the corresponding inverse image on the source as
before, and again use the same letters for the new data.
Now the pure $\Z_p$ part of the target degree group acts
trivially on $T_tJ_Y$ at each of these $t$, since reduction
has pro-$t$ kernel.

Split the target degree by a lift of Frobenius, and project
$\Pi_V$ onto $T_tJ_Y\rtimes\hZ$. On $\alpha(\Delta_U)$
projection to the first component is a homomorphism by the
preceding triviality. Its image contains $(F_Y-1)T_tJ_Y$
because $\alpha(\Delta_U)$ contains all commutators. It is
therefore surjective after tensoring with $\Q_t$. The action
of a degree-one lift on the source intertwines with $F_Y^v$,
where $v\in\hZ$ lifts $u$ with zero $p$-component. In fact
conjugation on the first component has no translation term
when the element being conjugated has degree acting trivially.

By positive $p_Y$-rank we can choose a Frobenius eigenvalue
$\lambda$ of $J_Y$ which is a unit at a place above $p_Y$.
Thus $\lambda$ and $\lambda'=q_Y/\lambda$ are two eigenvalues
whose ratio is not a root of unity. For each of the primes $t$
and embeddings under consideration, at least one of
$\lambda^v,(\lambda')^v$ is not $q_X$ times a root of unity.
Indeed powers by $v$ of a non-torsion local unit are non-torsion
since $v_t$ is a unit, as one sees after raising to a sufficiently
divisible integral power and taking a $t$-adic logarithm.

Project onto a nonzero eigenfunctional with that eigenvalue
for the action of $F_Y^v$ (composition on the right).
The resulting functional on $\Delta_U$ is nonzero by the
rational surjectivity just proved. It kills every inertia group, since
a nonzero value on inertia at degree $d$ would force the $d$-th
power of the eigenvalue to equal $q_X^d$. This argument avoids
requiring a common finite set of punctures. The kernel of the
map to the geometric fundamental group of the compactification
is topologically normally generated by the inertia groups, by
normalization in finite covers and the unramified criterion.
The functional thus factors through $T_tJ_X$. In particular at
least one of the two powers occurs among the finitely many
Frobenius eigenvalues of $J_X$, for each prime and embedding
under consideration.

Apply Lemma~\ref{lem:kummer} to all pairs made from one of the
two target eigenvalues and any eigenvalue of $J_X$, in a common
Galois field $L$, with $D(x)=\operatorname{ord}_{p_X}N_{L/\Q}(x)$.
If $p_X\ne p_Y$, this homomorphism vanishes on both possible
first entries and is strictly positive on every second entry,
by the Weil bounds and the unit property away from the
characteristic. This is impossible. For the common characteristic,
for each $r\ne p$ the equation becomes
$v_r[L:\Q]a_Y/2=[L:\Q]a_X/2$.
This proves the formula, and the unit property at each
$r\ne p$ gives $a_X/a_Y\in p^\Z$.
\end{proof}

\section{Comparison of twisted Frobenius spectra}
\label{sec:comparison}

We work over a common field of constants, as will be the case
on the covers constructed in Section~\ref{sec:mix}. Let this field be
$k=\F_q$ of characteristic $p$. Let $k_m=\F_{q^m}$, $Q=q^m$.
Write $F$ for the $q$-power Frobenius on varieties over $k$, also
acting on geometric points, and $F_X,F_Y$ when a distinction is
needed. Write $g,h$ for the genera of the smooth projective models
$X,Y$, with $h\ge2$. For either $Z=U,V$ let
\[
       D_Z=d_Z^{-1}(\Z_p)\subset\Pi_Z,
       \qquad \Z_p\subset\hZ\text{ supported at }p .
\]

\begin{definition}\label{def:comparison}
For this part of the proof we consider continuous homomorphisms
$\alpha:\Pi_U\to\Pi_V$ satisfying
\begin{equation}\label{eq:weak}
 (d_V\circ\alpha)^{(p')}=d_U^{(p')},\qquad
 \alpha(\Delta_U)\triangleleft D_V,\qquad
 D_V/\alpha(\Delta_U)\ \text{pro-}p.
\end{equation}
Surjectivity of $\alpha$ is not required here.
\end{definition}

\subsection{Frobenius projectors on Tate modules}
For $t\ne p$ let $T_t J_Y$ be the geometric Tate module. Let
$e_{Y,t}$ denote the projector onto the submodule fixed by the
subgroup $\Z_p$ of $\hZ$ acting by powers of $F_Y$. It is the
average over a finite $p$-group since the kernel of reduction in
$\GL_{2h}(\Z_t)$ is pro-$t$. Define $e_{X,t}$ likewise.

\begin{lemma}\label{lem:projection}
A homomorphism satisfying \eqref{eq:weak} defines a natural
Frobenius-equivariant homomorphism
\[
          u_t:T_t J_X\longrightarrow e_{Y,t} T_t J_Y
\]
which is surjective and satisfies $u_t e_{X,t}=u_t$.
It is functorial under compatible maps of pairs over the same
field, using pushforward on Jacobians.
\end{lemma}

\begin{proof}
Split the target degree by a lift of arithmetic Frobenius and
map $\Pi_V$ to $T_tJ_Y\rtimes\hZ$ via the compact geometric
abelianization. On $D_V$ the first coordinate followed by
$e_{Y,t}$ is a homomorphism. It is independent of the splitting,
since two splittings there differ after projection by a continuous
homomorphism from $\Z_p$ to a pro-$t$ group. Conjugation on
$D_V$ by any element of $\Pi_V$ acts on the projected coordinate
by the corresponding power of $F_Y$, depending only on the
prime-to-$p$ component of its degree. The translation term in
conjugation is killed by the projector.
The projected image of $\alpha(\Delta_U)$ is all of $e_{Y,t}T_tJ_Y$
because the image of $D_V$ is all of it and the remaining quotient
would be both pro-$t$ and pro-$p$.

The resulting homomorphism on $\Delta_U$ intertwines arithmetic
Frobenius by \eqref{eq:weak}. It vanishes on every inertia group at
the omitted geometric points of $X$. Indeed each such inertia group
maps through its tame $t$-quotient, on which a power $F_X^b$ fixing
the point acts by $q^b$. No eigenvalue of $F_Y^b$ has this absolute
value. This argument applies one point at a time even for the
generic point of $X$, since every geometric point over the finite
field has finite orbit. Killing every such inertia group gives a
map through $\Delta_X$, by the characterization of finite
unramified covers of a regular curve and passage to inverse limits.
Its pro-$t$ abelianization is $T_tJ_X$. Equivariance gives
$u_te_{X,t}=u_t$. Functoriality follows from the description
on $D_V$ and independence of the splitting.
\end{proof}

On the geometric point groups let
$u:J_X(\bar k)\to J_Y(\bar k)$ be induced by the $u_t$ on all
$t$-primary parts for $t\ne p$, and zero on the $p$-primary part.
We use the identification of the $t$-primary torsion with
$T_t\otimes_{\Z_t}(\Q_t/\Z_t)$ and the fact that all geometric
points are torsion. Put $u_m=u|_{J_X(k_m)}$, $A_m=J_Y(k_m)$.
The subscripts on $u_t$ and $u_m$ will be distinguished by the
domains of the maps.

Choose divisors $E_X,E_Y$ of degree one over $k$. Such divisors
exist by the point bounds over all sufficiently large extensions.
For an effective divisor $D$ of degree $j$ on $X$ over $k_m$, set
\begin{equation}\label{eq:affine}
              w_{m,j}(D)=u_m([D-jE_X])+j b_m\in A_m
\end{equation}
with a prime-to-$p$ torsion point $b_m$ specified below.
Write $W_j(Z)\subset J_Z$ for the Abel image of the degree-$j$
symmetric power of $Z=X,Y$ with translation by $-jE_Z$, and
$W_j=W_j(Y)$.

\begin{lemma}\label{lem:chars}
Let $m$ be prime to $p$. On the compact curve $Y_{k_m}$ take
rank-one characters associated to the prime-to-$p$ characters
$\chi$ of $A_m$ by the Abel map defined using $E_Y$ and the
Lang isogeny. Their restrictions to $V_{k_m}$ pull back along
$\alpha$ to characters extending to $X_{k_m}$. For some
$b_m$ independent of $\chi$, the trace function of the resulting
sheaf at $x\in X(k_{mj})$ over $k_{mj}$ is
\[
                  \chi\left(w_{m,j}
                      \left(\sum_{i=0}^{j-1}F_X^{mi}x\right)\right).
\]
For $\chi\ne1$ both sheaves are geometrically nontrivial.
\end{lemma}

\begin{proof}
By \eqref{eq:weak}, $\alpha$ maps the groups over $k_m$ into
one another because $p\nmid m$. For $t\ne p$, the $t$-primary
group of rational points is the quotient of the Tate module by
$F^m-1$. Explicitly this identification sends a vector $v$
modulo $(F^m-1)T_t$ to $(F^m-1)^{-1}v$ modulo $T_t$. The
$F^m-1$ coinvariants are unchanged by first applying the
projector $e_t$. Indeed $m\hZ$ acts trivially on that finite
quotient and contains $\Z_p$, so $e_t$ acts there as the
identity. It commutes with $F^m-1$, giving the claim integrally. The map induced
on these coinvariants by Lemma~\ref{lem:projection} is therefore
the map on prime-to-$p$ points induced by $u_m$.

More explicitly, the Lang isogeny $F^m-1$ on a Jacobian gives
this quotient of the geometric abelianization. A rational point
acts by translation by that point under arithmetic Frobenius on
the Lang fibre, and for a closed point one gets the sum of its
conjugates. We take the character on this quotient with the sign
giving trace $\chi$ for geometric Frobenius on the target.
On $D_V$ its prime-to-$p$ values factor through the projected
coordinate of Lemma~\ref{lem:projection}, since its restriction
to any split copy of $\Z_p$ is trivial. The pullback thus kills
the omitted inertia groups on the source and extends to
$X_{k_m}$. On degree-zero divisor classes it is given, with
the same sign convention, by $\chi\circ u_m$. One may see this
by comparing with the source Lang character for $\chi\circ u_m$.
The two characters agree on the geometric group and their ratio
therefore factors through degree. Its trace in degree one,
equivalently the trace of the pullback evaluated on $E_X$,
supplies $b_m$ by finite character duality, since this trace is
multiplicative in $\chi$.
Unramified class field theory, or the preceding Lang description
on Frobenius elements, now gives the displayed formula. If $x$ has degree $d$ over $k_m$
dividing $j$, the extension raises its Frobenius trace to the
power $j/d$, exactly the multiplicity of its orbit in the sum.
Finally the surjection on projected geometric modules gives
geometric nontriviality.
\end{proof}

\subsection{A choice of coefficient prime for each eigenvalue}

\begin{lemma}\label{lem:chooseprime}
Let $\lambda$ be a nonzero algebraic number of infinite
multiplicative order. For every prime $p$ there are infinitely
many rational primes $t\ne p$ and embeddings into $\ol\Q_t$
for which $\lambda$ is a unit whose reduction has order prime
to $p$. At such a place the continuous powers of $\lambda$
are trivial on $\Z_p\subset\hZ$.
\end{lemma}

\begin{proof}
Take a finite Galois number field $L$ containing $\lambda$ and
choose compatible $p$-power roots of $\lambda$. Over
$L(\mu_{p^\infty})$ the Kummer homomorphism has open image in
$\Z_p(1)$ by the independence argument in Lemma~\ref{lem:kummer}.
Suppose the image contains $p^b\Z_p(1)$. Choose an element of
$\Gal(\ol\Q/L)$ fixing the chosen $p^b$-th root and $\mu_{p^b}$
with nontrivial cyclotomic action. Its Kummer cocycle takes value
in $p^b\Z_p(1)$. Multiplication on the left by an element over
$L(\mu_{p^\infty})$ corrects that value to zero. We obtain
$\sigma$ fixing all chosen roots with cyclotomic character
$\gamma\ne1$. Put $a=v_p(\gamma-1)$. Apply Chebotarev to the
normal closure of $L(\lambda^{1/p^a},\mu_{p^{a+1}})$ with
Frobenius the restriction of $\sigma$ at the chosen place.
Then $t$ splits in $L$, $v_p(t-1)=a$ and $\lambda$ reduces
to a $p^a$-th power in $\F_t^\times$, outside finitely many
exceptions. The last assertion follows since the kernel of
reduction on local units is pro-$t$.
\end{proof}

\begin{proposition}\label{prop:spectral}
Under \eqref{eq:weak}, for $m$ prime to $p$ and $1\ne\chi$ as in
Lemma~\ref{lem:chars}, the multiset of geometric Frobenius
eigenvalues on the twisted first cohomology of $Y_{\bar k}$ is
contained, with multiplicities, in the corresponding multiset
for $X_{\bar k}$.
\end{proposition}

\begin{proof}
All twists have finite order. The characteristic polynomial on
each compact curve has algebraic coefficients independent of the
auxiliary prime in the sense of using the same abstract character
values. Indeed it is the $L$-polynomial given by the Euler
product, since cohomology in degrees zero and two vanishes.
All eigenvalues have complex absolute value $\sqrt Q$ by purity
\cite[Th\'eor\`eme~3.3.1]{WeilII}. Equivalently, these spaces
are character summands of first cohomology on finite \'etale
covers, so the curve case of the Weil conjectures suffices.
Fix one target eigenvalue $\lambda$. Apply
Lemma~\ref{lem:chooseprime} to it and use the resulting coefficient
prime $t$ and embedding. On the entire generalized
$\lambda$-eigenspace for geometric Frobenius over $k_m$ the
$p$-part of the degree action is trivial. The scalar part has
this property by construction and the unipotent part has pro-$t$
closure. The subgroup supported at $p$ for $k_m$ equals that
for $k$, since $m$ is prime to $p$.

Denote the coefficient representation by $L_\chi$, also using
the notation for its pullbacks. The natural inflation
\[
 H^1(\Delta_Y,L_\chi)\longrightarrow H^1(\Delta_V,L_\chi)
\]
is injective. Its chosen generalized eigenspace belongs to
the image of the restriction isomorphism
\[
           H^1(D_V,L_\chi)\ \simeq\
                  H^1(\Delta_V,L_\chi)^{\Z_p}.
\]
We give a direct verification for continuous cochains, since
the geometric group of a generic point need not be finitely
generated. Work in a finite extension of $\Q_t$ containing the
character values and the eigenvalue, enlarging it if necessary.
For $N\triangleleft D$ and a rank-one module $L$ on which $N$
acts nontrivially, restriction is an isomorphism
\[
               H^1(D,L)\simeq H^1(N,L)^{D/N}.
\]
Indeed, for an invariant class represented by $z$, define $w_d$
for $d\in D$ by
\begin{equation}\label{eq:extendcocycle}
             d\,z(d^{-1}nd)-z(n)=(n-1)w_d\qquad(n\in N).
\end{equation}
Existence is invariance of the class. Evaluation at one $n$
acting by a scalar different from one gives uniqueness and
continuity. Applying the formula to a product gives
$w_{dd'}=w_d+d w_{d'}$, and $w_n=z(n)$ on $N$.
Conversely any extension must satisfy the formula. Subtracting
a coboundary proves injectivity.

Apply this first to $\Delta_V$ and then to $\alpha(\Delta_U)$
inside $D_V$. Both restrictions of the character are nontrivial
by Lemma~\ref{lem:chars}. Thus restriction to the latter subgroup
is injective, and inflation along $\Delta_U\to\alpha(\Delta_U)$
remains injective. For a curve we use the identification of
first \'etale cohomology with continuous first cohomology of the
fundamental group. At finite level it follows from the torsor
description. For a stable coefficient lattice one passes to the
inverse limit, with no $\varprojlim^1$ term from the finite
groups of invariants, and then inverts $t$. Continuous cochains
on compact groups have bounded image, so clearing denominators
is legitimate.

The construction respects Frobenius over
$k_m$. Indeed a lift on the source maps to a target lift modulo
$D_V$, and inner action of $D_V$ on its own cohomology with the
corresponding coefficient action is trivial.

Finally the resulting generalized eigenspace lies in
$H^1(\Delta_X,L_\chi)$ inside $H^1(\Delta_U,L_\chi)$.
For each omitted geometric point, restrict a cocycle to inertia,
on which the coefficients are trivial by Lemma~\ref{lem:chars}.
This restriction factors through the tame $\Z_t(1)$ quotient.
For a power of geometric Frobenius over $k_m$ fixing the point,
say its $b$-th power, choose a lift in the decomposition group.
The lift acts on tame inertia by $Q^{-b}$. Thus on the
resulting Hom space the eigenvalue is $Q^b$ times a root of
unity, since the coefficient action has finite order.
Changing the lift by a geometric element leaves the action
on geometric cohomology unchanged. The restriction is thus zero on our space
of weight one. This holds at every omitted point. Since inertia acts
trivially on the coefficients, the cocycle also vanishes on
its conjugates and on the closed normal subgroup they generate.
Inflation-restriction gives the desired inclusion on compact
cohomology. In the generic case this argument never requires
a bound on the number of possible ramification points of a
$t$-adic cocycle. Repeating the argument for each eigenvalue
proves the proposition.
\end{proof}

In particular $g\ge h$. Indeed as $m\to\infty$ through degrees
prime to $p$, the $p$-primary part of $A_m$ stays bounded. On
the \'etale $p$-adic Tate module choose $a$ prime to $p$ so that
$F^a$ is unipotent modulo $p$. The quotient by $F^{am}-1$
then has the same size as the quotient by $F^a-1$, since
$\sum_{i=0}^{m-1}F^{ai}$ is invertible modulo $p$.
This also bounds the quotient by $F^m-1$. Thus nontrivial
prime-to-$p$ characters exist for large $m$, and comparison
of dimensions gives $2g-2\ge2h-2$.

Write
\[
           c=\frac{g-1}{h-1},\qquad n=2h-2,\qquad K=\lceil 2c\rceil+1.
\]
For the next steps we will impose additional conditions
\begin{equation}\label{eq:large}
        \operatorname{gon}_{\bar k}(Y)>2K,\qquad
        n E_Y\sim K_Y,\qquad h>K .
\end{equation}
Here $K_Y$ denotes a canonical divisor and the geometric
gonality is the least degree of a nonconstant map to $\PP^1$
over $\bar k$. In Section~\ref{sec:partial} we obtain these
conditions by passing to an abelian cover.

\section{Small central weights and supports}\label{sec:smallweights}

Assume in this section that $Y/k$ is nonhyperelliptic, $n=2h-2$,
and the divisor $E_Y$ of degree one satisfies $nE_Y\sim K_Y$.
Write $s:Y\hookrightarrow J_Y$ for the corresponding Abel map.
Fix a prime $\ell\ne\operatorname{char} k$, an identification of
$\overline{\Q}_\ell$ with $\C$ and the half Tate twist for which
geometric Frobenius acts by $q^{-1/2}$. Put
\[
                  M=s_*\overline{\Q}_\ell[1](1/2).
\]
We use the Tannakian formalism of Forey--Fres\'an--Kowalski
\cite{FFK}, with notation and numbering from the authors'
monograph. Their Chapter~11 attributes the group computation
to Katz. We work with convolution on the abelian variety $J_Y$
and with perverse sheaves modulo the negligible objects, those of
Euler characteristic zero. The representation afforded by $M$
has dimension $n$. Its geometric and arithmetic Tannaka groups
are both $\SL_n$. Here Theorem~11.1(3) of \cite{FFK} gives
$\SL_n\subseteq G_{\rm geom}\subseteq G_{\rm arith}\subseteq\GL_n$.
The determinant calculation in the proof of Corollary~11.4(2)
there gives the other inclusion. It uses the normalization
$nE_Y\sim K_Y$.

One can also see the determinant in the convolution category.
By the alternating projector calculation below,
$\bigwedge^n M$ is obtained from $Y^{(n)}\to J_Y$
with shift $n$ and twist $n/2$. Its fibres away from $0$ are
projective spaces of dimension $h-2$ by Riemann--Roch, and its
fibre at $0$ has dimension $h-1$. Over the complement of $0$ the
even cohomology sheaves in degrees $2i$ before shifting are the
constant Tate sheaves $\ol\Q_\ell(-i)$ for $0\le i\le h-2$,
as follows from powers of the relative hyperplane class
(or by descent from local projective bundle charts). The odd
ones vanish. Stratifying by $0$ and its complement, the class of
the direct image is therefore a sum of constant complexes on the
whole Jacobian and the extra skyscraper at $0$ in degree $2h-2$
with twist $-(h-1)$ before normalization. The constants are
negligible. The shift and twist turn the extra summand into
the class of the tensor unit. Since the determinant is a
one-dimensional representation, equality in the Grothendieck
group identifies it with the unit.

For an irreducible $\SL_n$-character $\theta$, choose a polynomial
Schur representation of $\GL_n$ restricting to that representation
of $\SL_n$. We write $P_\theta$ for the non-negligible arithmetic
simple perverse sheaf representing the resulting simple object.
It occurs among the constituents of perverse degree zero of a
proper convolution power of $M$ and is pure of weight zero
by the purity theorem for proper direct images
\cite[\S\S5.3--5.4]{BBD}.
Indeed the quotient functor is exact on perverse sheaves.
In a composition series of the perverse convolution the simple
factors either disappear or remain simple. The latter give
all the constituents of the tensor power in the quotient,
including the chosen Schur representation. The image of a surviving
simple factor determines its isomorphism class. Indeed, neither
of two such simple objects has a nonzero negligible subobject
or quotient, so passage to the Serre quotient preserves the
Hom group between them.
After base change it is semisimple by purity, and the equality
of the two groups gives simplicity in the geometric quotient.
The sum of all negligible geometric summands would be Frobenius
stable and hence must be zero. Thus $P_\theta$ is geometrically
simple. Its support is geometrically irreducible.

We use two properties of these objects. If $1\ne\chi$ is a
character of $A_m$, let $U_\chi$ be the semisimple conjugacy
class of geometric Frobenius on
$H^1(Y_{\bar k},s^*\mathcal L_\chi)(1/2)$, where $\mathcal L_\chi$
is the Lang sheaf with trace function $\chi$ over $k_m$. We use
the convention that tensoring by $\mathcal L_\chi$ multiplies
trace functions by $\chi$. Then
\begin{enumerate}
\item $U_\chi$ is a conjugacy class in $\SU(n)$, and the uniform
measures on these classes for $1\ne\chi$ tend as $m\to\infty$
to the image of Haar probability measure on $\SU(n)$.
\item With $a_{\theta,m}$ the trace function of $P_\theta$,
\begin{equation}\label{eq:MellinMiddle}
       \theta(U_\chi)=\sum_{z\in A_m}a_{\theta,m}(z)\chi(z).
\end{equation}
\end{enumerate}
The first assertion is \cite[Corollary 11.4(2)]{FFK}.
For the second, the Abel map is surjective on geometric abelian
fundamental groups, so the twisted curve cohomology for $\chi\ne1$
is concentrated in degree one. This is weak unramifiedness for
$M$. The cones in \cite[Lemma~3.27]{FFK} vanish by properness of
addition on $J_Y$, so each such character is unramified. Apply
\cite[Lemma~3.34(2), Definition~3.35 and Remark~3.36]{FFK} over
$k_m$ with the chosen Schur representation of $\GL_n$.
We may use the same $P_\theta$ over every $k_m$ because exact
base change commutes with proper convolution and the Schur
projector and preserves negligible objects, whose Euler
characteristic is geometric. The restricted simple
representative is still geometrically simple. Its twisted
cohomology is concentrated in degree zero and its Frobenius
trace is $\theta(U_\chi)$. The trace
formula gives \eqref{eq:MellinMiddle} for every $\chi\ne1$.
In particular this formula can be used on subfamilies of twists.

Weissauer \cite{Weiss}
studies symmetric powers and Schur projectors for convolution
on Jacobians. Over $\C$, Kr\"amer \cite[Lemma~4.3,
Proposition~4.4 and Theorem~4.5]{Krae} uses conormal fibres
and Weyl orbits of weights to bound supports on a
nonhyperelliptic Jacobian. We need a specific inclusion for
every central residue in the indicated range in positive
characteristic. We compute the cycles of products of exterior
powers directly over $\bar k$.

\begin{lemma}\label{lem:balanced}
If $\theta$ has central character $\zeta I\mapsto\zeta^j$ on
$\mu_n$, with $1\le j<h$, then the geometric support of
$P_\theta$ contains $W_j$. In particular its dimension is at
least $j$, with equality only if that support is $W_j$.
For every nontrivial $\theta$, including those of trivial
central character, the support has positive dimension.
\end{lemma}

\begin{proof}
We show that a weight involving $j$ distinct letters occurs
with positive multiplicity on a general cotangent fibre.
The inclusion of singular supports under proper pushforward
alone would also allow the sum of $j$ copies of a single
point, a locus of dimension one.

\smallskip\noindent\textit{Restriction to a general cotangent fibre.}
Over $\bar k$ identify $T^*J_Y$ with
$J_Y\times H^0(Y,\Omega^1_Y)$. Let $\Omega$ be an algebraic closure of the function
field of this vector space over $\bar k$ and let $\omega$ be its
geometric generic point. Write $Z_\omega(P)$ for the zero-cycle
on $J_Y(\Omega)$ obtained by restricting the characteristic cycle
of $P$ to this fibre of the second projection. Components with
nondense projection disappear. All surviving components are
generically finite over the vector space, and we keep the lengths
after base change to $\Omega$. For a perverse sheaf this
is an effective cycle of degree its Euler characteristic, and all
points lie in its support. Indeed the characteristic cycle is
effective and the index formula computes its intersection with the
zero section. The projection of the cycle to the vector space is
proper, as the Jacobian is projective. Its pushforward is a
multiple of the fundamental cycle of that space. Compatibility
of refined intersection with proper pushforward computes this
multiple both at zero and on the geometric generic fibre.

Here and below we use the numbering of \cite[Proposition 4.14
and Theorem 6.13]{SaitoCC} for positivity and the index formula.
We apply the results for finite coefficients via the
decomposition homomorphism of \cite[\S\S5.13--5.18]{UYZ}.
We work over $\bar k$, where condition (F) there holds since
the absolute Galois group is trivial. Theorem~5.17 there gives
compatibility with direct image, and Definition~5.18 gives the
cycle after reduction. All projectors below are applied to
characteristic-zero objects before taking this homomorphism. For positivity
one can reduce each simple perverse sheaf separately. Choose a
stable lattice over the integers of a finite coefficient field on
the lisse stratum and take the integral perverse intermediate
extension of its shift. Multiplication by the uniformizer has zero
perverse kernel since the kernel would be supported on the
boundary. The derived reduction is therefore perverse. This gives
positivity after reduction, and compatibility with direct image
to the point preserves the Euler characteristic. In particular
$Z_\omega$ vanishes on negligible perverse objects. In passing
from a proper derived convolution to its tensor product in the
perverse quotient, all nonzero perverse degrees are negligible
by \cite[Lemma~3.8(2),(3) and Proposition~3.10]{FFK}.
Indeed negligible complexes form a convolution ideal, so this
also applies inductively to multiple factors and their direct
summands. Taking alternating sums of perverse cohomology thus
defines an additive map on the Grothendieck group of the
quotient with values in $\Z[J_Y(\Omega)]$. Below we compute it
on particular products directly.

\smallskip\noindent\textit{Products of exterior powers.}
Choose $\omega$ general, with simple zero divisor
$p_1+\cdots+p_n$, possible since the canonical map is an embedding.
More explicitly, vanishing to order two at a specified point
imposes two independent linear conditions. Varying this point
gives an incidence of dimension at most $h-1$, also in
characteristic two.
For $0\le a\le n$ the exterior power $\bigwedge^a M$ in the
convolution category is represented, modulo negligible terms, by
the derived pushforward from the smooth symmetric power $Y^{(a)}$
of the constant sheaf shifted by $a$ and twisted by $a/2$, along
$D\mapsto[D-aE_Y]$. Indeed alternating projection on the
convolution of the shifted copies of $M$ is symmetric projection
on the ordinary factors, by the sign of the shifts. The
symmetric invariants of the finite pushforward along
$Y^a\to Y^{(a)}$ are the constant sheaf, as is seen on geometric
fibres, also along the diagonals. In fact the symmetric group acts
transitively on each geometric fibre, and a finite map has no
higher direct images of the constant sheaf. This argument works
when the characteristic divides $a!$.

For a product of such exterior powers take
\[
 f:\prod_{\nu=1}^b Y^{(a_\nu)}\longrightarrow J_Y,\qquad
 (D_\nu)_\nu\longmapsto\sum_\nu[D_\nu-a_\nu E_Y],
             \qquad l=\sum_\nu a_\nu .
\]
The complex upstairs is again the shifted and normalized constant
sheaf. We check the dimension hypothesis of the direct image
formula \cite[Theorem 2.2.5]{SaitoPF}. The singular support upstairs
is the zero section. At $D$ the transpose of the differential
of the Abel map is restriction of a differential to $D$, by
duality applied to the coboundary of
$0\to\mathcal O_Y\to\mathcal O_Y(D)\to\mathcal O_D(D)\to0$.
Consequently the covectors in the correspondence over any
nonzero $\eta\in H^0(Y,\Omega^1_Y)$ come from tuples with
$D_\nu\le\operatorname{div}\eta$ for all $\nu$. There are
finitely many such tuples, including when a zero is multiple,
because the local rings of the smooth curve are discrete
valuation rings. The fibre over the zero covector before
pushforward may have dimension $l>h$. Its image lies in the
zero section. Hence the image $f_\circ\Sing$ of the entire
correspondence has dimension at most $h$. The map is projective
with smooth source and projective smooth target, as required.

Over general $\omega$, the zero-section pullback is transverse
at each contributing tuple. Within one divisor the points are
distinct, so one may use them as local coordinates up to an
\'etale ordering. The ordered configuration is an \'etale
torsor under a constant group even in characteristics dividing
its order. The equations are the vanishing of the
differential at the selected points, with nonzero first
derivative at every simple zero. Coordinates in different factors
are independent even when they select the same point. Each tuple
thus contributes with multiplicity one before pushforward. The
sign of the shift by $l$ cancels the sign $(-1)^l$ for the
constant sheaf. It follows that the cycle on the general fibre
is
\begin{equation}\label{eq:subsetcycles}
       \prod_{\nu=1}^b e_{a_\nu}(z_1,\ldots,z_n),
         \qquad z_i=\big\langle [p_i-E_Y]\big\rangle .
\end{equation}
Here $\langle x\rangle$ is the symbol of a point in the
integral group ring of geometric points of the Jacobian,
$\langle x\rangle\langle y\rangle=\langle x+y\rangle$, and
$e_a$ denotes the elementary symmetric polynomial. This holds as an equality of zero-cycles with multiplicities. Indeed the direct image
formula is in cycles on the indicated support of dimension at
most $h$, and the computation above is over its generic
cotangent parameter.

\smallskip\noindent\textit{The balanced weight.}
Represent $\theta$ by a polynomial Schur character
$s_\lambda$ for a partition with at most $n$ rows. The
Jacobi--Trudi identity in the elementary symmetric functions
writes it as an integral linear combination of the products in
\eqref{eq:subsetcycles}, discarding $e_a$ for $a>n$ and using
$e_0=1$. This is an identity of representations in the
Grothendieck ring after restriction to $\SL_n$. Hence
\[
                     Z_\omega(P_\theta)=s_\lambda(z_1,\ldots,z_n).
\]
The ambiguity of adding full columns is harmless since
$\prod_i z_i=\langle0\rangle$. Write $|\lambda|=an+j$,
$a\ge0$. The partition with $j$ entries $a+1$ and $n-j$ entries
$a$ is dominated by $\lambda$, being the most balanced
partition of this size in $n$ parts. By the Kostka positivity
criterion the corresponding monomial, and by symmetry each of
its permutations, occurs with positive coefficient in
$s_\lambda$. All other coefficients are nonnegative. Even when
point symbols coincide there is therefore no cancellation.
The projection of the characteristic cycle is contained in
the support of the sheaf. Thus the base change of this support
to $\Omega$ contains
\[
                   \Big[\sum_{i\in I}p_i-jE_Y\Big],
                             \qquad |I|=j .
\]
These points sweep a dense subset of $W_j$ as $\omega$ varies.
Indeed on the open set of $j$ distinct independent canonical
points, the differentials vanishing there form a bundle of
rank $h-j$. The incidence dominates the differential space
since its dimension is $h$ and its nonzero fibres over that
space are finite. Its projection to the symmetric power is
dominant as well. Over differentials with simple zero divisor each
geometric generic tuple in this incidence selects one of the
subsets just considered. Closedness therefore puts the image
of the entire incidence in the support. Finally $W_j$ has
dimension $j$ by Riemann--Roch and independence of general
canonical points. The support is irreducible, giving the
assertion in case of equality.

For the last assertion a geometrically simple perverse sheaf
with zero-dimensional support would be a rank-one skyscraper.
Its Euler characteristic, hence its Tannakian dimension, would
be one. The only one-dimensional representation of $\SL_n$ is
trivial.
\end{proof}

\section{A short mixed moment from spectral containment}\label{sec:fejer}

Put $H_m=A_m[p^\infty]$, $B_m=A_m/H_m$, where $p$ is the
characteristic, and write $\rho_m$ for the quotient. We identify
$B_m$ with the prime-to-$p$ summand when a lift is needed.

\begin{proposition}\label{prop:short}
Assume the hypotheses of Section~\ref{sec:smallweights}, and
let $K$ be a positive integer with $K<h$ and $K+1>c$.
Consider a sequence of extension degrees tending to infinity
with $\#H_m$ bounded. In this proposition one may take arbitrary
functions $w_{m,j}:X^{(j)}(k_m)\to B_m$, $1\le j\le K$,
independent of $\chi$. Suppose that for each
$1\ne\chi\in\widehat B_m$ we have a geometrically nontrivial
finite order lisse rank-one sheaf $\mathcal B_\chi$ on $X_{k_m}$.
Assume its trace at $x\in X(k_{mj})$ over this extension is
$\chi(w_{m,j}(\sum_{i=0}^{j-1} F^{mi}x))$ for $1\le j\le K$,
where in the application we reduce \eqref{eq:affine} modulo $H_m$.
Let $V_\chi$ be the normalized
geometric Frobenius class on its first cohomology, of size $2g-2=cn$.
Suppose we have the inclusion of multisets
\begin{equation}\label{eq:incmiddle}
             \operatorname{Spec} U_\chi
                       \subseteq\operatorname{Spec} V_\chi .
\end{equation}
Then there exist a fixed $1\le j\le K$, a subsequence and
$z_m\in H_m$ on it such that
\begin{equation}\label{eq:manyout}
 \#\{w_{m,j}(D)+z_m\in W_j(k_m):D\in X^{(j)}(k_m)\}\gg Q^j ,
\end{equation}
using the prime-to-$p$ lift. The left side counts distinct
outputs. The implicit constant may depend on the fixed curves
and the subsequence.
\end{proposition}

\begin{proof}
\smallskip\noindent\textit{A restricted family of twists.}
We check that $U_\chi$ still has limiting Haar distribution
when $\chi$ runs over the nontrivial characters of $B_m$.
Fix an irreducible character $\theta$ and set $a=a_{\theta,m}$,
$S=\operatorname{supp} P_\theta$, $d=\dim S$.
Take a smooth dense open $S^0$ over $k$ on which $P_\theta$
is a shifted local system. On $S^0$ we have $|a(z)|=O(Q^{-d/2})$
by purity. We use the weight and intermediate extension
bounds of \cite[\S\S1.4, 5.1--5.4]{BBD}.
Choose a fixed stratification adapted to the ordinary cohomology
sheaves. On the boundary the intermediate extension satisfies
$\dim(\supp \mathcal H^i(P_\theta)\cap(S\setminus S^0))<-i$,
with support here understood as the locus of nonzero stalks.
Thus on a boundary stratum of dimension $b$ only degrees
$i\le-b-1$ can contribute. The weights there are at most $i$,
so the trace is $O(Q^{-(b+1)/2})$. The ranks and the number
of strata are independent of $m$. Counting $O(Q^b)$ points
on such a stratum gives, for counting measure on $A_m$,
\[
            \|a\|_2=O(1),\qquad
            \|a\,\mathbf 1_{S\setminus S^0}\|_2=O(Q^{-1/2}).
\]
For nontrivial $\theta$ we have $d>0$ by Lemma~\ref{lem:balanced},
so the supremum norm tends to zero. By orthogonality the mean
of the Fourier transform of $a$ over $\widehat B_m$ equals
$\sum_{z\in H_m}a(z)=o(1)$. Removing the trivial character costs
$O(\sqrt{\#A_m}/\#B_m)=o(1)$ by Cauchy--Schwarz. Thus
\eqref{eq:MellinMiddle} and Peter--Weyl give the assertion.
We need no equidistribution for $V_\chi$.

\smallskip\noindent\textit{Forcing a nonzero moment.}
Give the nontrivial $\chi$ uniform probability and introduce an
independent uniform $\zeta\in\mu_n$. Put
$U=\zeta U_\chi$, $V=\zeta V_\chi$. This operation preserves
\eqref{eq:incmiddle} and preserves the limiting Haar distribution
of $U$. For $|z|=1$ the polynomial
\[
 \mathcal F_K(z)=\frac{1}{K+1}\left|\sum_{i=0}^K z^i\right|^2
    =1+2\operatorname{Re}\sum_{j=1}^K
                  \left(1-\frac{j}{K+1}\right)z^j
\]
is nonnegative and has value $K+1$ at $1$. Take $\epsilon>0$
so that $K+1>c+\epsilon$. On a sufficiently small invariant
neighborhood of the identity in $\SU(n)$ all eigenvalues of
$U$ satisfy $\mathcal F_K(z)>c+\epsilon$. On this event,
\[
       2\operatorname{Re}\sum_{j=1}^K
        \left(1-\frac{j}{K+1}\right)\Tr(V^j)>n\epsilon .
\]
Indeed the sum of the kernel over the spectrum of $V$ is at
least the sum over the spectrum of $U$, and we subtract $cn$.
Multiply by a continuous nonnegative class function of $U$
supported there with positive Haar integral. The resulting
average is bounded below by a positive constant for all large
$m$. Uniformly approximate the function by a finite linear
combination of conjugates of irreducible characters, by
Peter--Weyl. The error in the averaged expression is bounded by
$2Kcn$ times the error of approximation. Passing to a
subsequence gives a fixed $1\le j\le K$ and an irreducible
character $\theta$ with
\[
          \left|\mathbb E\,\Tr(V^j)\overline{\theta(U)}\right|
                    \ge \delta>0 .
\]
Averaging over $\zeta$ kills this expression unless $\theta$
has central character $j$ modulo $n$. Indeed if the central exponent is $r$, the scalar average
contributes $n^{-1}\sum_{\zeta\in\mu_n}\zeta^{j-r}$. Thus for
the surviving term the average is the original character
average without $\zeta$, and $1\le j<h$ is the representative
required by Lemma~\ref{lem:balanced}.

\smallskip\noindent\textit{Returning to divisors.}
Let $N(z)$ count the points $x\in X(k_{mj})$ such that
\[
         w_{m,j}\left(\sum_{i=0}^{j-1} F^{mi}x\right)=z.
\]
An orbit of length less than $j$ is counted using the repeated
divisor. The assumed trace formula on fibres gives
\[
       f(z)=-Q^{-j/2}N(z),\qquad
       \widehat f(\chi)=\sum_{z\in B_m} f(z)\chi(z)
                         =\Tr(V_\chi^j)
                  \quad(\chi\ne1).
\]
Indeed the trace on the rank-one fibre over $k_{mj}$ is the
character evaluated on the degree-$j$ orbit divisor, and degrees
zero and two of the twisted cohomology vanish. Use counting
measure on $B_m$ and probability measure on its dual. Then
\[
          \|f\|_1=O(Q^{j/2}),\qquad \|f\|_2=O(1).
\]
The first estimate is the point bound on $X$, and the second
follows by Plancherel from $|\Tr(V_\chi^j)|\le cn$ and the
bound $O(Q^j/\# B_m)=O(Q^{j-h})$ for the squared contribution
of the trivial character.

Write $a'=\rho_{m,*}a$ for summation along the fibres. Since
the images of $S^0$ and its boundary may overlap, we define
$a'_0$ and $a'_\partial$ by restricting $a$ to the respective
strata before summing. Then $a'=a'_0+a'_\partial$.
The operator norm of
$\rho_{m,*}$ on counting $L^2$ is at most $\sqrt{\#H_m}$
by Cauchy--Schwarz on each fibre, and on the supremum norm
it is at most $\#H_m$. Thus
\[
   \|a'_0\|_\infty\ll Q^{-d/2},\qquad
   \|a'_\partial\|_2\ll Q^{-1/2},\qquad \|a'\|_2\ll 1 .
\]
By \eqref{eq:MellinMiddle} and Plancherel the lower bound for
the moment implies, on the chosen subsequence for large $m$,
\[
                 \left|\sum_{z\in B_m} f(z)\overline{a'(z)}\right|
                     \ge \delta/2 .
\]
More precisely, for $b=\#B_m\asymp Q^h$ the scalar product
equals $(1-1/b)$ times the nontrivial-character moment plus
$b^{-1}\widehat f(1)\overline{\widehat{a'}(1)}$.
This last term is $O(Q^{(j-h)/2})$ since
$|\widehat f(1)|\ll Q^{j/2}$ and
$|\widehat{a'}(1)|\le\sqrt{b}\,\|a'\|_2$. The boundary costs
at most $\|f\|_2\|a'_\partial\|_2=O(Q^{-1/2})$.
If $d>j$, the contribution on $S^0$
is $O(Q^{(j-d)/2})$ by the bound on $\|f\|_1$. Thus
Lemma~\ref{lem:balanced} forces $S=W_j$. A final application
of Cauchy--Schwarz bounds the contribution on $S^0$ by
\[
       O\left(Q^{-j/2}
           \#\{z\in \rho_m(S^0(k_m)):N(z)>0\}^{1/2}\right).
\]
The norm $\|f\|_2$ controls any multiplicities in $N(z)$ here.
There are consequently $\gg Q^j$ distinct outputs in this
projection. Choosing a lift in $W_j(k_m)$ for each one and
using the pigeonhole principle for the bounded group $H_m$
gives \eqref{eq:manyout}.
\end{proof}

\section{Interpolation on symmetric powers}\label{sec:interpolation}

In this section $X,Y$ are a fixed pair of smooth projective curves
over $k$ satisfying \eqref{eq:large}. Write $s_j:X^{(j)}\to J_X$ for
the Abel map $D\mapsto[D-jE_X]$, and $s:Y\hookrightarrow J_Y$ as
above. We allow any homomorphism $u:J_X(\bar k)\to J_Y(\bar k)$
commuting with $F$. Its restriction to $J_X(k_m)$ is denoted by $u_m$.

\begin{proposition}\label{prop:abel}
Suppose that for a fixed $1\le j\le K$, some sequence $m\to\infty$
and translations $d_m\in J_Y(k_m)$, there are $\gg Q^j$ distinct values
\begin{equation}\label{eq:density}
        u_m(s_j(D))+d_m\in W_j(k_m),\qquad D\in X^{(j)}(k_m).
\end{equation}
Let $B_\infty$ be the subgroup of $J_X(\bar k)$ consisting of
points belonging to $J_X(k_m)$ for all sufficiently late terms
of the sequence. There are a nonconstant $\bar k$-morphism
$f:X_{\bar k}\to Y_{\bar k}$ and $\beta\in\hZ$ such that
\begin{equation}\label{eq:abelresult}
         u=F^\beta f_* \quad\text{on every divisible subgroup of }B_\infty .
\end{equation}
For a given $X,Y,k$, the morphism $f$ can be chosen from a fixed
finite list independent of the sequence and of the translations.
\end{proposition}

Here $f_*$ is pushforward of divisor classes. The finite list
allows passage to further limits.

Goel \cite[Theorem~B, Lemmas~2.1 and 3.1, \S4]{Goel} treats a
fixed equivariant affine map from a curve into a Jacobian,
with a positive proportion of hits on the target curve along
degrees eventually divisible by every positive integer. His
Corollary~C answers \cite[Question~1.4]{CV22}. Goel
\cite[Lemmas~2.1 and A.2]{GoelPV} also treats a
higher-dimensional target with trivial scheme-theoretic
translation stabilizer, starting from a curve and a pointwise
limit of morphisms with a nonconcentration hypothesis. We use
his long difference tuples, separation by Frobenius powers,
lattice approximation, degree comparison and bounded-image
argument.

Here the source is $X^{(j)}$ and the translations $d_m$ vary.
The distinct outputs in \eqref{eq:density} control the
exceptional tuples. We recover the original curve from $W_j$
and keep the conclusion on divisible subgroups of $B_\infty$,
since in our application all the degrees are prime to $p$.

\subsection{Recovering a class from differences}

We record the specialization of \cite[Lemma~A.2]{GoelPV}
to $W_j$ with an explicit length bound and a uniform gap.

\begin{lemma}\label{lem:recovery}
Put $V_0=W_j$ and choose an integer $s_0>h$. The map
\[
 \mathcal D:V_0^{s_0}\longrightarrow J_Y^{s_0-1},\qquad
 (P_0,\ldots,P_{s_0-1})\longmapsto(P_i-P_0)_{1\le i<s_0}
\]
is birational onto its closed image $B$. There are a dense open
$O\subset V_0^{s_0}$ defined over $k$ and an integer $L\ge1$
with the following properties. On $O$ one can recover $P_0$ by
a fixed rational map $B\dashrightarrow V_0$ regular at
$\mathcal D(P_0,\ldots,P_{s_0-1})$.
For every choice of nonnegative integers
$e_0<\cdots<e_{s_0-1}$ with successive gaps at least $L$, the tuple
$(F^{e_i}P)_i$ lies in $O$ for general $P\in V_0$.
\end{lemma}

\begin{proof}
By gonality, any effective divisor on $Y_{\bar k}$ of degree at
most $2K$ is the only effective divisor in its class. Its points
with their scheme structure impose independent conditions on
canonical sections by Riemann--Roch. The Abel map on $Y^{(j)}$
is a closed immersion. Indeed its geometric fibres over the
image are singletons and its differential is injective even
at a nonreduced divisor, by the restriction description in
Lemma~\ref{lem:balanced}. The map is proper and quasi-finite,
hence finite. Each nonempty geometric fibre is a reduced
point by the tangent calculation. Nakayama's lemma applied
to the finite direct image of the structure sheaf gives the
closed immersion. At $j$ distinct points the tangent space,
translated to the origin, is the span of their canonical
directions. Two disjoint general divisors of degree $j$
impose $2j$ independent conditions, so these two translated
tangent spaces intersect in zero.

The group of geometric translations stabilizing $V_0$ is trivial.
If $V_0+z=V_0$, fix effective divisors $D_0,D'_0$ of degree $j$
with $[D'_0-D_0]=z$. For general $D$ take $D'$ with $[D'-D]=z$.
Then $D'+D_0=D+D'_0$ by the same gonality bound. Taking $D$
disjoint from $D_0$ gives $D'=D$. The Lie algebra of the
stabilizer lies in every translated tangent space, so it too
is zero. This verifies scheme-theoretic triviality.
For $z\ne0$ we therefore have
$\dim(V_0\cap(V_0-z))\le j-1$.
Varying the common translation shows that the locus of tuples
admitting a second tuple with the same differences has dimension
at most $h+s_0(j-1)<s_0j$. The differential of $\mathcal D$
has kernel the intersection of the translated tangent spaces,
generically zero. This proves birationality, including separability.
More precisely the function field extension is generically
finite separable and a general geometric fibre has one point.
Take $O$ to be the preimage of a dense open of $B$ over which
$\mathcal D$ is an isomorphism. The construction is over $k$.

Take a nonempty affine open $V_1\subset V_0$ over $k$. In the
product $V_1^{s_0}$, the open $O$ contains a nonempty principal
open defined by a nonzero regular function of the form
\[
             \sum_{\nu} c_\nu\prod_{i=0}^{s_0-1} a_{\nu_i}(P_i),
\]
where $c_\nu\in k$ and the finite family of regular functions
$a_1,\ldots,a_b$ is linearly independent over $k$.
For $L$ sufficiently large this family is linearly independent
over $\bar k(V_0)^{q^L}$. To verify this, expand at a smooth
geometric point of the affine open in regular parameters
$x_1,\ldots,x_j$. The functions are independent over $\bar k$
by geometric integrality. By injectivity into the completed local
ring, a finite set of Taylor coefficients already has matrix of rank
$b$. Choose $q^L$ larger than every exponent occurring in these
coefficients. The decomposition
\[
 \bar k[[x_1,\ldots,x_j]]
       =\bigoplus_{0\le d_i<q^L}
            x_1^{d_1}\cdots x_j^{d_j}\,
            \bar k[[x_1^{q^L},\ldots,x_j^{q^L}]]
\]
then gives a coefficient matrix with a minor of rank $b$ modulo the
maximal ideal. Its determinant is a unit, which proves independence
by passage to fraction fields.

Substitute $P_i=F^{e_i}P$. Each $a_\nu$ is defined over $k$,
so we may first remove a common $q^{e_0}$-th power. Terms from
all indices $i>0$ are then $q^L$-th powers. If the resulting
sum vanished, the coefficient of each $a_{\nu_0}(P)$ would
vanish by independence. At least one such coefficient comes
from a nonzero tensor in the remaining indices. Repeating
the argument with $e_1-e_0$ as the common exponent and then
with successive gaps would force all its scalar coefficients
to vanish. This proves the claim uniformly for the stated gaps.
\end{proof}

\subsection{Small algebraic representatives}
We apply the difference map to replace a homomorphism on
rational points by a homomorphism of Jacobians of controlled
degree. The translation $d_m$ contributes a constant term
to each difference of Frobenius translates.

\begin{lemma}\label{lem:algebraic}
Under \eqref{eq:density}, for each sufficiently large $m$ in the
sequence there exist a $k_m$-homomorphism $a_m:J_X\to J_Y$,
a point $b'_m\in J_Y(k_m)$ and a nonnegative integer $r_m$
such that
\begin{align}
 b'_m+a_m(s_j(X^{(j)}))&=W_j,\label{eq:images}\\
 b'_m+a_m(s_j(D))&=F^{r_m}(u_m(s_j(D))+d_m)
             \label{eq:agreement}
\end{align}
where the second equality holds for $\gg Q^j$ divisors
$D\in X^{(j)}(k_m)$ with pairwise distinct right sides. The
constant is independent of $m$ in the sequence.
\end{lemma}

\begin{proof}
We apply the approximation argument of \cite[\S3]{Goel}
and \cite[\S2.1]{GoelPV} with the intersection degree on the
source symmetric power. Set $\Lambda=\Hom_k(J_X,J_Y)$. This is a free abelian group of
finite rank. For each $m$ there exists $\lambda_m\in\Lambda$ which
induces $u_m$ on $J_X(k_m)$. To see this, for each prime $t$
first restrict $u$ to geometric $t^r$-torsion for all $r$.
These restrictions are compatible both with the inclusions and
with multiplication by $t$, and commute with Frobenius. For
$t\ne p$ they thus give a map of integral Tate modules.
At $p$ they give a map of the \'etale parts of the
$p$-divisible groups. Over a perfect field the reduced subgroups
are functorial and split the connected--\'etale sequences at
every finite level. Extend by zero on the connected parts.
By the integral Tate theorem \cite[Part I, Theorems~3--6]{WM},
using the contravariant Dieudonn\'e description at $p$, we
obtain an element of $\Lambda\otimes\Z_t$ for each $t$.
For $u$ from Section~\ref{sec:comparison} one simply takes the
zero element at $p$. If $t^r$ exactly divides $\#J_X(k_m)$,
agreement modulo $t^r$ suffices on the entire rational
$t$-primary subgroup. The Chinese remainder theorem in
$\Lambda$ gives a simultaneous representative. This uses the
map on all geometric points before restricting to $k_m$.

Put $S_X=X^{(j)}$, a smooth projective geometrically integral
variety of dimension $j$. Fix a very ample divisor $D_X$ on
$S_X$ and a symmetric very ample line bundle $H$ on $J_Y$, both
over $k$. Use on $\Lambda_\mathbf R$ the norm given by
\[
             \|a\|^2=\deg\big(c_1((a\circ s_j)^*H)\cdot D_X^{j-1}\big).
\]
This is a rational quadratic form by the theorem of the cube.
The differences of $s_j(S_X)$ generate $J_X$, so a nonzero
homomorphism is nonconstant there and the displayed intersection
number is positive. Positivity on nonzero rational vectors implies
positive definiteness over $\mathbf R$ for this rational form.
Indeed a negative value would persist on nearby rational vectors
and a nonzero radical would have a rational vector.
If $T$ is postcomposition by $F$, then
$\|Ta\|=\sqrt q\,\|a\|$ since $F^*H\simeq H^{\otimes q}$.

Let $s_0,L$ be as in Lemma~\ref{lem:recovery}. For fixed
$\epsilon>0$, cover the compact torus $\Lambda_\mathbf R/\Lambda$
by finitely many sets of diameter at most $\epsilon$.
Consider the points
\[
         (T^m-1)^{-1}T^e\lambda_m \pmod\Lambda,
                        \qquad e=0,L,2L,\ldots,ML .
\]
The inverse exists by the norm identity, which also gives
$\|T^m-1\|_{\rm op}\le\sqrt Q+1$. Taking $M$ large enough
in terms of this covering and $s_0$, there are $s_0$ indices
$e_0<\cdots<e_{s_0-1}$ whose points lie in a common set.
For $1\le i<s_0$ choose $\gamma_i\in\Lambda$ so that
\[
 \lambda'_i=(T^{e_i}-T^{e_0})\lambda_m-(T^m-1)\gamma_i
        \quad\text{satisfies}\quad
 \|\lambda'_i\|\le(\sqrt Q+1)\epsilon .
\]
All these indices are bounded independently of $m$ for fixed
$\epsilon$. Define a $k_m$-morphism
\[
 \Phi:S_X\longrightarrow J_Y^{s_0-1},\qquad
 D\longmapsto(\lambda'_i(s_j(D))+(F^{e_i}-F^{e_0})d_m)_{1\le i<s_0}.
\]
For each $D\in S_X(k_m)$ with $P=u_m(s_j(D))+d_m\in W_j(k_m)$,
we have
\begin{equation}\label{eq:phidiff}
               \Phi(D)=\mathcal D((F^{e_i}P)_i),
\end{equation}
since the terms with $T^m-1$ vanish on rational points over $k_m$.

At least $\eta Q^j$ distinct outputs $P$ occur for some $\eta>0$
independent of $m$. Choose one $D$ for each.
We claim $\Phi(S_X)\subset B$ for sufficiently small fixed
$\epsilon$ and all sufficiently large $m$. Embed the product
of Jacobians by the external product of the chosen very ample
bundles and fix homogeneous equations cutting out $B$. If an
equation of degree $a$ pulls back nontrivially, the divisor
of its pullback has degree in the $D_X$ embedding at most
\[
              a\sum_{i=1}^{s_0-1}\|\lambda'_i\|^2
                 \le 4a(s_0-1)\epsilon^2 Q.
\]
Translation preserves numerical equivalence of line bundles.
An effective divisor of degree $d$ in this fixed embedding has
$O(d Q^{j-1})$ rational points over $k_m$, with a constant
independent of the divisor. Indeed, on an affine chart
an irreducible positive-dimensional component can be sliced by
a nonconstant coordinate at all $Q$ values. Induction on
dimension and the hyperplane degree bound give the estimate,
summing degrees over geometric components and charts. The
resulting bound $O(\epsilon^2 Q^j)$ contradicts
\eqref{eq:phidiff} if $\epsilon$ was chosen sufficiently small.
In particular the coefficient in this bound depends only on
the fixed projective embeddings, $s_0$ and the finite list of
equations for $B$. Choose $\epsilon$ so that this coefficient
times $\epsilon^2$ is less than $\eta$, then fix $M$, and only
then let $m$ tend to infinity.

Fix that $\epsilon$. By Lemma~\ref{lem:recovery}, for each of
the finitely many possible tuples of indices, the locus in $V_0$
where the corresponding Frobenius tuple lies outside $O$ is a
proper closed subset. Together these loci have $O(Q^{j-1})$
rational points. For all other chosen outputs, composing $\Phi$
with the rational recovery map gives $F^{e_0}P$. In particular the image of $\Phi$ meets the domain of recovery.
Its inverse image is dense in $S_X$, and the composition is a
rational map over $k_m$ defined at the corresponding divisors. As a map to $J_Y$ it extends over all
of $S_X$ by Weil's extension theorem \cite[Theorem~3.2]{Milne}. Its image still lies in
the closed subvariety $V_0$.

Pulling back to $X^j$ gives a symmetric morphism to $J_Y$.
By the universal property of the Jacobian and rigidity for
maps of products to abelian varieties, it has the form
\[
             (x_1,\ldots,x_j)\longmapsto
                b'_m+\sum_{i=1}^j a_m([x_i-E_X]).
\]
Indeed, over $\bar k$ one first subtracts the maps on the
coordinate curves through a base point. The remaining map is
constant by rigidity. Symmetry makes the homomorphisms on the
factors identical. The expression is unique, so both
$a_m$ and $b'_m$ descend to $k_m$. The equality on $X^j$ gives
the claimed expression on $S_X$ by surjectivity. This proves
\eqref{eq:agreement} with $r_m=e_0$.

It remains to prove surjectivity onto $V_0$. Write $B'=a_m(J_X)$.
If $\dim B'<j$, the translate $b'_m+B'$ has
$O(Q^{j-1})$ rational points by the Weil bound for abelian
varieties, uniformly in $m$. This contradicts the number of
distinct values in \eqref{eq:agreement}. If $\dim B'\ge j$,
the $j$-fold sum of the curve $C_m=a_m(s_1(X))$ has dimension
$j$. In fact if the dimension stops growing earlier, an
irreducible sum is stabilized by every difference of points of
$C_m$, hence by $B'$ itself, which is impossible in smaller
dimension. This proves \eqref{eq:images}.
\end{proof}

\subsection{Recognition of the curve in the symmetric sum}

For complex principally polarized abelian varieties the
recognition of a curve summand of a theta divisor is treated by
Schreieder \cite[Theorem~1]{Sch}. For the small symmetric powers
here a direct divisor argument works in arbitrary characteristic.

\begin{lemma}\label{lem:directions}
Let $C\subset J_{Y,\bar k}$ be an integral curve. If the sum of $j$
copies of $C$ is a translate of $W_j$ for some $1\le j\le K$, then
$C$ is a translate of $s(Y)$.
\end{lemma}

\begin{proof}
For $x_1,\ldots,x_j\in C(\bar k)$ let $D(x_1,\ldots,x_j)$ be the
unique effective divisor of degree $j$ whose Abel class is the
sum of the $x_i$ plus the specified translation. If one entry
changes from $y$ to $x$, the change in $D$ as a divisor depends
only on $x$ and $y$. Indeed two such changes agree in $\Pic^0(Y)$,
so after cross addition the two effective divisors of degree $2j$
are linearly equivalent. They coincide by gonality.
Call this change $A(x,y)$. Changing the entries one at a time,
\[
               D(x,\ldots,x)-D(y,\ldots,y)=j A(x,y)
\]
in the free abelian group of divisors. This identity compares
integer coefficients even when $p\mid j$. The diagonal divisor
varies since multiplication by $j$ on an abelian variety is finite.
For two distinct diagonal divisors, all coefficient differences
are divisible by $j$ and each divisor is effective of degree $j$.
Thus both are $j$ times a point. It follows that every diagonal
divisor is $jP_x$ for some $P_x\in Y(\bar k)$.
Consequently $A(x,y)=P_x-P_y$ and $x-y=s(P_x)-s(P_y)$.
Fixing $y$ proves the assertion.
\end{proof}

\subsection{Removal of the finite error}

\begin{proof}[Proof of Proposition~\ref{prop:abel}]
By Lemmas~\ref{lem:algebraic} and \ref{lem:directions},
$C_m=a_m(s_1(X))$ is a translate of $s(Y)$. Translating and
applying the inverse Abel embedding gives a nonconstant geometric
morphism $f_m:X\to Y$ with $(f_m)_*=a_m$ on Jacobians.

The fields of definition of the $f_m$ are bounded independently
of the translations in \eqref{eq:density}. Indeed,
$\Hom_{\bar k}(J_X,J_Y)$ is finitely generated, so all its elements
are defined over one finite extension $k'/k$. The translate of
$s(Y)$ defining $C_m$ is unique by the trivial translation
stabilizer, and is therefore defined over $k'$. Thus $f_m$ is
defined over $k'$. This step does not assume that the
translations in \eqref{eq:density} are fixed by $F$.

There is a finite list of geometric morphisms $f_0:X\to Y$ such
that $f_m=F^{b}f_0$ with $b\ge0$ an integer. To see this, write
$q=p^a$. A morphism of inseparable degree $p^v$ factors through
the $p^v$-power relative Frobenius of the source, followed by a
separable map from the corresponding twist of $X$. The separable
degree is at most $c$ by Riemann--Hurwitz. Writing $v=ab+r$ with
$0\le r<a$, the $p^v$-twist is the $p^r$-twist since $X$ is
defined over $k$. The separable map is defined over $k'$ by
uniqueness of the factorization. There are finitely many such
maps of bounded degree over a finite field, for example by
parametrizing their graphs of bounded degree in the product.
Moving $F^b$ from the source to the target conjugates the map by
a field automorphism of $k'$, still giving a finite list.
This list depends only on the two curves over $k$.

We now adapt the finite-error argument of
\cite[\S4]{Goel} and \cite[\S2.2]{GoelPV}.
Define $v_m=a_m-F^{r_m}u$ on geometric points. By
\eqref{eq:agreement}, $v_m(s_j(D))$ takes a single value on a
set of $\gg Q^j$ distinct effective divisors of degree $j$
over $k_m$. Choose a fixed positive integer $t$ with $tj\ge 2g$.
Adding $t$ such divisors gives $\gg Q^{tj}$ distinct effective
divisors of degree $tj$, since the number of ordered splittings
of any one divisor is bounded in terms of $tj$. A fixed class
of degree $tj$ over $k_m$ has $O(Q^{tj-g})$ effective members by
Riemann--Roch. Hence a single fibre of $v_m$ on $J_X(k_m)$ has
$\gg Q^g$ elements. Consequently
\[
                  \#v_m(J_X(k_m))=O(1)
\]
uniformly along the sequence. Here we use
$\#J_X(k_m)\asymp Q^g$ and the equality of all nonempty
fibre sizes for a group homomorphism.

Pass to a subsequence with $f_m=F^{b_m'}f$ for a fixed member
$f$ of the finite list and $b_m'-r_m\to\beta$ in $\hZ$. Then
$u-F^{b_m'-r_m} f_*$ has uniformly bounded image on $J_X(k_m)$.
Every finite subset of $B_\infty$ is eventually in these groups,
and the Frobenius powers stabilize on each finite subset of its
image under $f_*$. If the uniform bound is $C_0$, then
$C_0+1$ distinct values on $B_\infty$ would therefore occur
at one sufficiently late finite level. Thus $u-F^\beta f_*$
has finite image on the original $B_\infty$. Its restriction to every divisible subgroup is zero.
\end{proof}

\section{A geometric map on projected Tate modules}\label{sec:partial}

\begin{proposition}\label{prop:partial}
Suppose \eqref{eq:weak} holds with $h\ge 2$. Assume there exists
a degree-one divisor $E_Y$ over $k$ with $(2h-2)E_Y\sim K_Y$,
and that for one prime $t_0\ne p$ we have $e_{Y,t_0}=1$.
Then there are a nonconstant $k$-morphism $f:X\to Y$ and
$\beta\in\hZ$ such that
\begin{equation}\label{eq:partial}
        u_t= F_Y^\beta e_{Y,t} f_{*t}\quad\text{for every }t\ne p.
\end{equation}
The notation $f_{*t}$ denotes the map on Tate modules induced by the pushforward
$f_*$ on Jacobians.
\end{proposition}

\subsection{Recovering equivariance}

\begin{lemma}\label{lem:eqv}
Suppose $a:J_X\to J_Y$ is a homomorphism over $\bar k$ for which
\[
                 a_t e_{X,t}=0\qquad(t\ne p).
\]
Then $a=0$.
\end{lemma}

\begin{proof}
For each distinct eigenvalue $\lambda$ of $F_X$ take the projector
$P_\lambda$ onto its generalized eigenspace, given by a polynomial
in $F_X$ over $\ol\Q$, using the characteristic polynomial of
Frobenius. More precisely, use the Chinese remainder
idempotents for the pairwise coprime factors
$(T-\lambda)^{m_\lambda}$ of this single polynomial over
$\ol\Q$, where $m_\lambda$ is the multiplicity.
Cayley--Hamilton and Tate injectivity make their evaluations
orthogonal idempotents in
$\End_{\bar k}(J_X)\otimes_\Z\ol\Q$ with sum $1$.
Choose $t$ and an embedding into $\ol\Q_t$ as in
Lemma~\ref{lem:chooseprime} for this $\lambda$. Its generalized
eigenspace is fixed by the pure $p$-part of Frobenius.
This follows for the scalar by the lemma, and for the
unipotent part since its powers have pro-$t$ closure. Thus
$e_{X,t}P_\lambda=P_\lambda$ at the chosen place, so $aP_\lambda$
acts by zero on the rational Tate module over $\ol\Q_t$.
The natural map on geometric Hom groups remains injective after
this scalar extension. Indeed all geometric homomorphisms are
defined over one finite extension, where one can use the
injectivity in the Tate theorem and extend scalars from $\Q_t$.
Thus $aP_\lambda=0$ in $\Hom_{\bar k}(J_X,J_Y)\otimes_\Z\ol\Q$.
These equalities now belong to one characteristic-zero
vector space, even though the testing prime can change with
$\lambda$. Summing over $\lambda$ gives the result.
\end{proof}

For a smooth projective curve $Y$ of genus at least two, its
Abel image has trivial geometric translation stabilizer.
A translation preserving the image would give an automorphism
acting trivially on $J_Y$, hence trivially on rational first
cohomology. The automorphism has finite order. The quotient by its
cyclic group has first cohomology equal to the invariant subspace,
by finite pushforward and averaging in characteristic-zero
coefficients. The quotient therefore has the same genus, which
forces the group to be trivial by Riemann--Hurwitz. This also
proves that the action of $\Aut_{\bar k}Y$ on a non-characteristic
rational Tate module is faithful. Consequently two nonconstant
geometric maps from a fixed smooth projective curve to $Y$ with
the same map on one such Tate module are equal. Indeed their maps
on Jacobians agree by Tate injectivity, so their Abel images as
maps differ by a translation. In particular a nonconstant map of curves whose
Jacobian homomorphism commutes with $q$-Frobenius descends to $k$,
by comparison with its Galois conjugate.

\begin{lemma}\label{lem:largepartial}
If \eqref{eq:weak} and \eqref{eq:large} hold, then
\eqref{eq:partial} holds for a nonconstant $k$-morphism $f$
and a single $\beta\in\hZ$, without assuming the existence of
$t_0$.
\end{lemma}

\begin{proof}
Let $m$ run through a sequence of positive integers prime to
$p$ tending to infinity and eventually divisible by every integer
prime to $p$, for instance the prime-to-$p$ parts of factorials.
Lemma~\ref{lem:chars} and Proposition~\ref{prop:spectral}
verify the assumptions on twists in Proposition~\ref{prop:short}.
The $p$-primary groups $H_m$ are bounded as shown in
Section~\ref{sec:comparison}. Apply that proposition, then
Proposition~\ref{prop:abel} with $d_m=jb_m+z_m$ using
\eqref{eq:affine} and \eqref{eq:manyout}.
For each $t\ne p$ the whole divisible subgroup
\[
              (e_{X,t}T_tJ_X)\otimes_{\Z_t}(\Q_t/\Z_t)
\]
is contained in $B_\infty$. Each point there has Frobenius
orbit size prime to $p$, as the action on its finite orbit
factors through $\hZ/\Z_p$. Thus it is eventually rational
even on the chosen subsequence. Evaluating \eqref{eq:abelresult}
on torsion of every order $t^r$ in this direct summand, then
taking the inverse limit, gives
\[
               u_t e_{X,t}=F_Y^\beta f_{*t}e_{X,t}
                                      \qquad(t\ne p).
\]
Here $f$ is initially geometric. Since $u_t$ is Frobenius
equivariant and $e_{X,t}$ commutes with $F_X$, the algebraic
homomorphism $F_Y f_*-f_*F_X$ vanishes on the projected parts
for all $t$. Lemma~\ref{lem:eqv} shows that $f_*$ commutes with
Frobenius. Thus $f$ descends to $k$, and
$f_{*t}e_{X,t}=e_{Y,t}f_{*t}$. This proves \eqref{eq:partial}.
\end{proof}

\subsection{Obtaining large gonality}

\begin{lemma}\label{lem:gonality}
Let $Y$ have genus $h\ge2$ over an algebraically closed field
of characteristic $p$. Fix a prime $l\ne p$. The connected
\'etale covers $Y_a\to Y$ corresponding to the full geometric
abelian quotient modulo $l^a$ have gonality tending to infinity.
\end{lemma}

\begin{proof}
Write $G=(\Z/l^a)^{2h}$ for the deck group. If there is a
nonconstant function of degree at most $d$ on $Y_a$, let $Z$
be the smooth projective curve whose function field is generated
by all its $G$-translates. The map $Y_a\to Z$ has degree at most
$d$. The kernel of the action of $G$ on $Z$ therefore has order
at most $d$. The genus of $Z$ is bounded in terms of $d$ alone.
Indeed at most $1+\lfloor\log_2 d\rfloor$ of the translates
suffice, since each strict enlargement after the first at least
halves the index. They give a birational map of $Z$ onto a curve
in a product of projective lines of Segre degree at most
$d(1+\lfloor\log_2d\rfloor)$, the sum of the degrees of the
chosen functions on $Z$. The genus of its normalization is
bounded by the arithmetic genus bound for a plane curve of
the same degree. To see why the projection can be taken birational
also in positive characteristic, first work in the linear span
of the curve. If its dimension exceeds two, a general centre of
codimension three misses the curve. Meeting a fixed secant
line imposes two conditions on the centre. The two-dimensional
family of pairs of distinct points therefore gives at most
finitely many identified pairs for a general centre. The
one-dimensional family of tangent lines at smooth points gives
none. The projection is thus generically injective and
separable. The cases of a line and a plane curve are immediate.

For genus at least two the tame Hurwitz bound now bounds the
order of the image of $G$. For genus one the subgroup of
translations has index at most $24$, by the automorphism bound
for a pointed elliptic curve, and lies in the $l^a$-torsion
since the group has exponent dividing $l^a$. In genus zero, the image has a cyclic subgroup
of index at most two, since it is abelian and hence preserves the pair of fixed
points of any nonidentity element of order prime to $p$. The
subgroup fixing both lies in the multiplicative group. In the latter two cases the image has order
$O(l^{2a})$. Each bound contradicts $|G|/d=l^{2ha}/d$ for large $a$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:partial}]
Use Lemma~\ref{lem:gonality} with $l=t_0$, and take $a$ large.
Realize the corresponding cover $\pi_Y:Y'\to Y$ over $k$ by
pulling back multiplication by $l^a$ on $J_Y$ under the Abel map.
The Abel map induces the full geometric abelian quotient
modulo $l^a$, so the pullback is geometrically connected.
It has degree $N=l^{2ha}$ and geometric deck group
$G=J_Y[l^a](\bar k)$. Since $e_{Y,l}=1$, the group becomes
constant over an extension $k_d/k$ of degree prime to $p$.
We may also arrange over such an extension that there is a divisor
$E_{Y'}$ of degree one with $NE_{Y'}\sim\pi_Y^*E_Y$.
Indeed the set of geometric roots in the Picard variety is a
torsor of cardinality prime to $p$, so the pro-$p$ subgroup of
the degree group fixes at least one of them. Its orbit under
Frobenius has size prime to $p$. A rational divisor class over
a finite field is represented by a rational divisor. Since $\pi_Y$
is \'etale, this gives $(2h'-2)E_{Y'}\sim K_{Y'}$ for $h'=g_{Y'}$.

For $p\nmid d$ the subgroup $d\hZ$ contains the full
$\Z_p$, so $\alpha$ carries the subgroup for $k_d$ into
its counterpart by \eqref{eq:weak}. The groups $D_U,D_V$
and the geometric groups are unchanged inside the original
groups, and $d\Z_p=\Z_p$. Thus \eqref{eq:weak}, the
projectors and the projected maps are unchanged with the new
normalization of degrees.
Over this field let $V'$ be the part of $Y'$ over $V$ and let
$U'$ be its pullback via $\alpha$. On geometric groups this
cover corresponds to reduction of the surjection $u_l$ modulo
$l^a$. Indeed the target deck quotient on $D_V$ is additive
and the split $\Z_p$ maps trivially into $G$.
In particular the geometric map onto $G$ on the source
is the composite
\[
 \Delta_U\longrightarrow T_lJ_X\xrightarrow{u_l}T_lJ_Y
                      \longrightarrow T_lJ_Y/l^aT_lJ_Y .
\]
It is surjective, and factors through the compact geometric
group by Lemma~\ref{lem:projection}. Thus the source cover is
geometrically connected, with the same deck group, and is
unramified even above the points of $X$ missing from $U$.
For a generic point this uses the same factorization at every
place. Its compactification $\pi_X:X'\to X_{k_d}$ is therefore
\'etale of degree $N$. In particular $g'-1=N(g-1)$, so the
numbers $c,K$ are unchanged. This use of an abelian cover of degree prime to
$p$ ensures that no new boundary ramification affects this step.

The restricted homomorphism still satisfies \eqref{eq:weak}.
Indeed $D_{V'}=D_V\cap\Pi_{V'}$ and
$\Delta_{U'}=\Delta_U\cap\alpha^{-1}(\Pi_{V'})$ after the common
base extension. Hence $\alpha(\Delta_{U'})=\alpha(\Delta_U)\cap
D_{V'}$, which is normal in $D_{V'}$, with quotient embedding
in $D_V/\alpha(\Delta_U)$. The degree condition restricts as
both covers are geometrically connected. Our choice of $a$
can ensure \eqref{eq:large} for the new pair. By
Lemma~\ref{lem:largepartial} we obtain a $k_d$-morphism $f':X'\to Y'$
with the corresponding identity for projected Tate modules over
$k_d$. Composing with $\pi_Y$ and using naturality gives
\begin{equation}\label{eq:auxpush}
    u_t\pi_{X*t}=F_Y^{d\beta'} e_{Y,t}(\pi_Y f')_{*t}
                       \qquad (t\ne p).
\end{equation}
In this formula pushforward by $\pi_Y$ commutes with the
projectors for the common base $k_d$, and the projector of $Y$
has not changed on extending the field. In particular this step
does not require $e_{Y',l}=1$ upstairs.

At $t=l$ the target projector is the identity. The left side
of \eqref{eq:auxpush} is invariant under all deck transformations
on $X'$, so the same is true of $(\pi_Y f')_{*l}$.
By faithfulness for maps to $Y$, the morphism $\pi_Y f'$ itself
is invariant. It descends through $\pi_X$ to a morphism
$f:X_{k_d}\to Y_{k_d}$. Since $\pi_{X*}$ is surjective on
rational Tate modules by the norm identity, \eqref{eq:auxpush}
gives \eqref{eq:partial} with $\beta=d\beta'$. At $l$ it also
shows that $f_*$ commutes with the original $q$-Frobenius, so
$f$ descends to $k$.
\end{proof}

\section{The characteristic component of degree}\label{sec:mix}

We return to a surjection $\alpha:\Pi_U\to\Pi_V$ over possibly
different finite fields. First assume $h=g_Y\ge2$. By
Proposition~\ref{prop:constants} we are in a common characteristic
$p$, with field sizes $p^{a_X},p^{a_Y}$ and
\[
          (d_V\circ\alpha)^{(p')}=(a_X/a_Y)d_U^{(p')}.
\]
Let $\epsilon_p\in\hZ$ have component $1$ at $p$ and $0$
elsewhere. For the moment $F_Y$ is Frobenius of the original
field of $Y$.

\begin{proposition}\label{prop:nomix}
The image of $\Delta_U$ lies in $\Delta_V$.
\end{proposition}

\begin{proof}
Suppose instead $d_V(\alpha(\Delta_U))=p^b\Z_p$ with $b<\infty$.
Choose a prime $t_0\ne p$. On $T_{t_0}J_Y$ the order of
$F_Y^{\epsilon_p}$ is a finite power of $p$, so we can choose
$a\ge b$ with $F_Y^{p^a\epsilon_p}=1$ on this module.
At some other prime $t_1\ne p$ this same power acts nontrivially.
Indeed the multiplier of Frobenius on the Weil pairing is $q_Y$.
The map $\hZ\to\prod_{t\ne p}\Z_t^\times$ given by powers of $q_Y$
is injective, since $q_Y$ has order $m$ modulo $q_Y^m-1$ for
every $m\ge2$. An exponent in the kernel is therefore in
$m\hZ$ for all $m$, hence is zero. The nonzero exponent
$p^a\epsilon_p$ must be detected at a prime distinct from
$t_0$. Choose $\delta\in\Delta_U$ with
$d_V(\alpha(\delta))=p^a\epsilon_p$.

Take a sufficiently divisible integer $D$, with
$r_X=D/a_X$ and $r_Y=D/a_Y$ both integral. We require
$p^b\mid r_X$, $p^{a+1}\mid r_Y$, and
$F_Y^{r_Y\epsilon_p}=1$ on both Tate modules just selected.
We also require that over $k=\F_{p^D}$ the curve $Y$ admit a
degree-one divisor $E_Y$ with $(2h-2)E_Y\sim K_Y$.
This last condition holds over a finite extension since
multiplication by $2h-2$ is surjective on geometric points of
the Jacobian and every geometric divisor is defined over a
finite field.

Set $V^\circ=V_k$ and define a connected cover of $U$ by
\[
           \Pi_{U^\circ}=
              d_U^{-1}(r_X\hZ)\cap
                       \alpha^{-1}(d_V^{-1}(r_Y\hZ)).
\]
Its full constant field has degree $r_X$ over $k_X$. To see this,
start with the $r_X$-th power of a lift of degree one on $U$.
Its target degree away from $p$ equals $r_Y$ away from $p$,
and the $p$-component is divisible by $p^b$. Multiplication by
an element of $\Delta_U$ can make that component zero. This
supplies an element of degree $r_X$ in the displayed subgroup.
We now view $U^\circ,V^\circ$ over the common $k$. Write
$X^\circ$ for the smooth projective model of $U^\circ$.

The restricted map satisfies \eqref{eq:weak}. The degrees
normalized by $r_X,r_Y$ coincide away from $p$. The image of
$\Delta_{U^\circ}$ is $\alpha(\Delta_U)\cap D_{V^\circ}$,
which is normal there. The image of $D_{V^\circ}$ in
$\Pi_V/\alpha(\Delta_U)$ is pro-$p$. Indeed every element of
$D_{V^\circ}$ lifts to $\Pi_U$ with degree supported at $p$,
by surjectivity and the relation away from $p$. Its image thus
lies in the image of $\Z_p$ under the quotient map
$\Pi_U/\Delta_U\to\Pi_V/\alpha(\Delta_U)$.

Apply Proposition~\ref{prop:partial} to this restricted map.
Both projectors at $t_0,t_1$ are the identity by construction.
It gives a single morphism $f:X^\circ\to Y_k$ and a single
exponent $\beta$ such that the surjective maps of
Lemma~\ref{lem:projection} at these two primes are
\[
                 u_t=(F_Y^{r_Y})^\beta f_{*t}.
\]
The subgroup $\Pi_{U^\circ}$ is normal in $\Pi_U$, so $\delta$
acts by a geometric deck transformation $\tau$ on $X^\circ$.
Its action on geometric abelianization is induced by conjugation
by $\delta$, using compatible deck conventions. We claim
\begin{equation}\label{eq:deckp}
              u_t\tau_{*t}=F_Y^{p^a\epsilon_p}u_t
                              \qquad(t=t_0,t_1).
\end{equation}
Indeed split the original target degree and compute in
$T_tJ_Y\rtimes\hZ$. The degree of every element of
$\alpha(\Delta_{U^\circ})$ acts trivially on $T_tJ_Y$ since
it lies in $r_Y\Z_p$. Conjugating by $\alpha(\delta)$ thus
multiplies its first coordinate by $F_Y^{p^a\epsilon_p}$
with no translation term. This first coordinate is exactly the
one used to define $u_t$, taking the restricted splitting for
$V^\circ$. In fact, if $(x,r)$ represents $\alpha(\delta)$
and $(y,s)$ represents a geometric source element after applying
$\alpha$, conjugation sends $y$ to
$F_Y^r y+(1-F_Y^s)x$. Here $s\in r_Y\Z_p$, so the second
term vanishes at both primes. This proves \eqref{eq:deckp}.

At $t_0$ the equation gives $(f\circ\tau)_{*t_0}=f_{*t_0}$
by cancelling the invertible operator $(F_Y^{r_Y})^\beta$.
Thus $f\circ\tau=f$ by the uniqueness for maps to $Y$.
At $t_1$ this would force $F_Y^{p^a\epsilon_p}$ to act trivially
on the image of $u_{t_1}$, which is all of $T_{t_1}J_Y$.
This contradicts the choice of $t_1$.
\end{proof}

\begin{corollary}\label{cor:degree}
For every surjection in either theorem the constant fields have
equal cardinalities, the degree map is the identity and
$\alpha(\Delta_U)=\Delta_V$.
\end{corollary}

\begin{proof}
For $h\ge2$, Proposition~\ref{prop:nomix} gives
$d_V\alpha=v d_U$ with $v\in\hZ^\times$, and surjectivity then
gives $\alpha(\Delta_U)=\Delta_V$. We use the argument of
Proposition~\ref{prop:constants} once more, this time also at
the test prime $r=p$. Pass as there to a cover with positive
$p$-rank if necessary. The property of sending geometric
elements to geometric elements is inherited, and the normalized
degree multiplier is unchanged, since the two constant field
extension degrees are now equal. Indeed the degree subgroup of
the preimage of an open subgroup of degree $b\hZ$ is
$v^{-1}(b\hZ)=b\hZ$ by surjectivity of $\alpha$. Moreover the geometric groups
still map surjectively. There is now no need to restrict the
coefficient prime $t$ by a congruence to make a pure $p$-action
trivial. On the geometric groups the target degree is zero.

For every sufficiently large $t\ne p$, take the same pair of
target eigenvalues $\lambda,\lambda'=q_Y/\lambda$ with nontorsion
ratio. At least one of $\lambda^v,(\lambda')^v$ differs from $q_X$
times a root of unity and therefore occurs on the compact
source Jacobian, by the same inertia argument. Here $q_X,q_Y$
are the field sizes at the current level. Apply
Lemma~\ref{lem:kummer} with any auxiliary congruence prime
different from $p$ in place of the prime named $p$ in that lemma.
Concretely, choose an auxiliary prime $p_0\ne p$ and impose
the progression modulo $p_0^3$ of that lemma. The local
equalities just obtained hold at every sufficiently large
testing prime in this progression. The norm valuation is
invariant under the entire Galois group, including inertia
at a place over $p_0$. Taking $r=p$ and the invariant functional
$\operatorname{ord}_p N_{L/\Q}$ gives $v_p=a_X/a_Y$ as well.
Thus $a_Yv=a_X$ in $\hZ$. Since $v$ is a unit, comparison at all
primes gives $a_X=a_Y$ and $v=1$. This conclusion passes back
through the equal constant extensions.

If $h<2$, take a connected finite \'etale cover of $V$ with
smooth projective model of genus at least two. Such covers
exist whenever a point of the model is omitted, including for
a generic point. For example, at an omitted closed point take an
Artin--Schreier cover with a single pole there of sufficiently
large order prime to the characteristic. Riemann--Roch gives the
function and the Artin--Schreier different formula gives unbounded
genus. Take the inverse image subgroup on the source. If the
full constant field degrees of the two covers are $b_X,b_Y$,
the result already proved gives equal field sizes upstairs and
$b_X d_V\alpha=b_Y d_U$ on the source subgroup. This last equality
holds everywhere by torsion-freeness of $\hZ$. Both degree maps
here are surjective, so $b_X=b_Y$, proving the corollary.
\end{proof}

\begin{proposition}\label{prop:allabel}
For a surjection with $h\ge2$, identify the two fields with
$k=\F_q$ by Corollary~\ref{cor:degree}. The homomorphism on
geometric groups induces maps on the unramified abelian
quotients $T_tJ_X\to T_tJ_Y$ for all $t\ne p$. They are of
the form
\[
                       F_Y^\beta f_{*t}\qquad(t\ne p)
\]
for one nonconstant $k$-morphism $f:X\to Y$ and one
$\beta\in\hZ$.
\end{proposition}

\begin{proof}
The map to $T_tJ_Y$ on geometric groups factors through $T_tJ_X$
by the same inertia argument as in Lemma~\ref{lem:projection},
now without projecting, since degrees are preserved.

Fix any nonempty finite set $S$ of primes different from $p$.
We may extend both constant fields by the same degree $d$,
arbitrarily divisible, since the subgroups then still map
surjectively. Their geometric groups have not changed. Choose
$d$ such that $E_Y$ as in Proposition~\ref{prop:partial} exists
over $k_d$ and the projectors for $F_Y^d$ at all $t\in S$ are
the identity. This is possible since the image of $\Z_p$ on
each Tate module in the finite list is finite. Condition
\eqref{eq:weak} holds by geometric surjectivity.
Proposition~\ref{prop:partial} thus gives the required identity
simultaneously on $S$, with an exponent $d\beta'$ and a
$k_d$-morphism $f_S$. On any of these Tate modules, the map on
the geometric groups commutes with the original $q$-Frobenius,
so $f_S$ descends to $k$.

The bounded separable degree argument of
Proposition~\ref{prop:abel} puts all these maps, up to
postcomposition by integral powers of $F_Y$, in a fixed finite
list over $k$. Absorb those powers into the exponents. The
conditions for each prime are closed on the product of this
finite list and the compact space $\hZ$, since Frobenius acts
continuously. The finite intersection property gives one map
and one exponent for all $t\ne p$.
\end{proof}

\section{Descent through all finite covers}\label{sec:descent}

\subsection{Uniqueness for a semilinear map}
For the rigidity of maps to quasi-affine targets from the
map on fundamental groups, see Tamagawa
\cite[Proposition~1.24]{Tam02} as discussed in
Achinger--Stix \cite[Theorem~A and Remark~1.1]{AS}.
Here the targets of the comparison are proper and only
the maps on the geometric Tate modules are given.

We use geometric curves with their full algebraically closed
constant field $\bar{\F}_p$. A semilinear morphism is a morphism
of schemes allowed to induce an automorphism on that field.
It is separable if the induced extension of function fields
is finite separable. It induces a map on geometric points
(viewed as closed points of the geometric curve) and hence on
divisors and on every prime-to-$p$ Tate module by pushforward.
This agrees with the map on the unramified geometric abelian
quotients of fundamental groups. For a linear map the assertion
follows from functoriality of the Abel maps, since changes of
base point are translations and act trivially on the fundamental
group of a Jacobian. For a change of constants it follows by
base change of the multiplication covers $[t^r]$ of the
Jacobian. A semilinear map factors into these two operations.
For instance, if a curve is defined over $\F_q$, the
semilinear automorphism whose pullback on constants is
$x\mapsto x^{q^{-\beta}}$, fixing the field of definition
pointwise and acting only on the scalar factor, acts on geometric
points by $F^\beta$. Here the notation denotes a profinite power
of the $q$-power automorphism, for $\beta\in\hZ$.

\begin{lemma}\label{lem:semilinear}
For geometric smooth proper connected curves $X_0,Y_0$ with
$g(Y_0)\ge2$, a separable semilinear morphism $X_0\to Y_0$
is determined by the induced maps on $T_tJ_{X_0}$ for all $t\ne p$.
Moreover any system of the form $F^\beta f_*$ on these modules,
for a nonconstant geometric morphism $f$ and a finite field
of definition of the target, has such a representative.
\end{lemma}

\begin{proof}
For existence, compose with the indicated semilinear automorphism.
If this morphism has inseparable degree $p^b$, factor its pullback
on function fields through the $p^b$-th powers and take the unique
$p^b$-th roots in the source field. This gives a separable
semilinear morphism. The discarded absolute Frobenius is the
identity on closed points, so the maps on divisor classes are
unchanged.

For uniqueness, let two such morphisms have degrees $d_i$ and
pullbacks on constants the $-\nu_i$ powers of $p$-Frobenius,
$\nu_i\in\hZ$. If $A_t$ is their common pushforward, its
symplectic transpose $A_t^\dagger$ with respect to the canonical
principal polarizations, after choosing a common basis of
$\Z_t(1)$, satisfies
\[
                    A_t A_t^\dagger=d_i p^{\nu_i}\,\mathrm{id}
                         \qquad(t\ne p).
\]
Indeed the linear part satisfies push-pull with factor $d_i$.
The change of algebraically closed constants takes the Weil
pairing to its $p^{\nu_i}$-th power by functoriality. More
explicitly the image of a closed point under the scalar change
is obtained by applying the inverse of the pullback on constants
to its coordinates. If $S$ is this change on Tate modules, then
$S^\dagger S=SS^\dagger=p^{\nu_i}\mathrm{id}$. Applying
push-pull to the linear part gives the displayed formula.
Consequently $d_1/d_2$ is a rational number of valuation zero
at all primes $t\ne p$, hence a power of $p$. The map
$\hZ\to\prod_{t\ne p}\Z_t^\times$ given by powers of $p$ is
injective, since $p$ has order $m$ modulo $p^m-1$ for every
$m\ge2$. Thus $\nu_1-\nu_2$ is an ordinary integer.

After composing one map with an integral nonnegative power of
absolute Frobenius their actions on constants agree, and their
pushforwards still agree. Make a common change of constants.
The resulting linear maps induce the same homomorphism of
Jacobians by faithfulness on a single Tate module. Their
composites with an Abel embedding of $Y_0$ differ by a
translation preserving the embedded curve. Such a translation
is trivial, since otherwise it would give a nonidentity curve
automorphism acting trivially on its Jacobian. The automorphism
has finite order since the genus is at least two, and the
quotient would have the same genus by taking invariants in
rational first cohomology, contradicting Riemann--Hurwitz.
Hence the adjusted maps coincide. The original maps were
separable, so the power of absolute Frobenius used in the
adjustment is zero.
\end{proof}

\subsection{Compatible morphisms}
Suppose first that $\alpha$ is surjective. By Corollary~\ref{cor:degree} the degree maps are identified. Choose separable closures of the function fields
and work inside the unions $\widetilde K_U,\widetilde K_V$ of
the corresponding finite extensions \'etale over $U,V$. In the
generic point case one takes the whole separable closure.
Fix identifications of the algebraic closures of the constants
with $\bar{\F}_p$. Take the cofinal system of open normal
subgroups $N_i\subset\Pi_V$ for which the target compactification
has genus at least two. Such a system is cofinal by passing to
one cover of this kind and then taking Galois closures and
composita. Use the subgroups $\alpha^{-1}N_i$ on the source.

Over $\bar{\F}_p$ let $X_i,Y_i$ denote the smooth proper curves
with function fields the composita with $\bar{\F}_p$ of the
fixed fields of $\alpha^{-1}N_i,N_i$, respectively. They are
geometrically connected and the transition maps are finite
separable. Equivalently we selected compatible geometric
components of the compactifications of the corresponding
connected covers. On this system $\Pi_U,\Pi_V$ act on the
respective curves by semilinear deck transformations, with the
convention that $\gamma$ acts by pullback $\gamma^{-1}$ on
the function fields. On geometric fundamental groups this
induces conjugation by $\gamma$, as seen by lifting the same
action to the full tower and conjugating its deck transformations.

Apply Proposition~\ref{prop:allabel} to the restricted
surjections at each level, and then Lemma~\ref{lem:semilinear}.
This gives separable semilinear morphisms
\[
                             f_i:X_i\longrightarrow Y_i
\]
whose pushforwards on all prime-to-$p$ Tate modules are the
ones induced by $\alpha$. The passage to a finite extension of
the full constants in computing these pushforwards does not
change the geometric groups. More precisely, the geometric subgroups at level $i$ are
\[
       \Delta_U\cap\alpha^{-1}N_i
       \quad\hbox{and}\quad \Delta_V\cap N_i .
\]
For $N_j\subseteq N_i$ denote the transition maps by
$\pi^X_{ji}$ and $\pi^Y_{ji}$. The map on each compact
unramified abelian quotient induced by inclusion of geometric
subgroups is the corresponding pushforward. This follows by
composing the covering map on the open curves with the inclusion
into the compact target, or by using the generic points.
Consequently
\[
      (\pi^Y_{ji})_{*t}(f_j)_{*t}
            =(f_i)_{*t}(\pi^X_{ji})_{*t}
                        \qquad(t\ne p).
\]
The maps $(f_i)_{*t}$ also intertwine each deck transformation
on the source with its image under $\alpha$, by the conjugation
description.

Both composites in each resulting square are separable
semilinear morphisms and agree on these Tate modules. By
Lemma~\ref{lem:semilinear} the squares themselves commute.
This proves compatibility and equivariance without any choices
of profinite Frobenius powers across levels. Taking the union of
the pullbacks gives an embedding
\[
               \iota:\widetilde K_V\lhook\joinrel\longrightarrow
                        \widetilde K_U,\qquad
        \iota\circ\alpha(\gamma)=\gamma\circ\iota.
\]
Only the target system needs to be cofinal here.
The union of the fields $K(X_i)$ lies in $\widetilde K_U$,
and we have made no assumption that these fields exhaust it.
Equivariance and surjectivity imply that $\iota$ restricts
to $K_V\to K_U$ by taking fixed fields. At any fixed
level $K(X_i)$ is separable algebraic over the image of $K_V$,
by separability of $f_i$ and of $K(Y_i)/K_V$. It contains
$K_U$, so the latter is separable over the image of $K_V$,
and finite by transcendence degree one and finite generation.
In the generic point case this already gives the asserted
diagram, including the upper arrow. In particular a surjection
of the absolute Galois groups is injective. Indeed $\widetilde K_U$ is separable algebraic over
$\iota(K_V)$ by transitivity of separability, hence also
over $\iota(\widetilde K_V)$. The latter field is separably
closed, so the top embedding is onto. Equivariance then
forces the kernel to be trivial.

\subsection{The missing points}
The descended embedding defines a finite generically \'etale
morphism of the proper curves. If $U,V$ are curves, no point of
$U$ maps to a missing point of $V$. Otherwise let $x\in U$ map
to $y\notin V$. Choose a finite Galois cover \'etale over $V$
with ramification index at $y$ larger than the degree of the
descended morphism. For example, take arbitrarily many
Artin--Schreier equations with right sides having only a pole
at $y$, of distinct sufficiently large orders prime to $p$,
available by Riemann--Roch. Every nonzero $\F_p$-combination
has pole order prime to $p$ and hence gives a ramified local
extension of degree $p$. This proves independence and total
ramification of the compositum there.

Its field embeds by $\iota$ into $\widetilde K_U$. The
compositum with $K_U$ inside that field is unramified over $x$,
contradicting multiplicativity of ramification indices in the
two towers. Thus the map restricts to $U\to V$. The same field
embeddings at all levels restrict to the \'etale covers by
normalization. The resulting map of towers is generically
pro-\'etale. Indeed, restrict to a dense open of $V$ over which
the bottom map is finite \'etale. Each target level $V_i$
receives the map from a finite source level $U_j$ over this
open, and $U_j\to V_i$ is then finite \'etale, since it is
a map between finite \'etale schemes over the same base.
Here $j$ ranges over all sufficiently high source levels of
the original tower, including refinements outside the chosen
inverse-image system. The pair can
be refined by increasing either level and then taking a
sufficiently high source level. The inverse limit of the
finite \'etale schemes $U_j\times_{V_i}\widetilde V$ over the
restricted target tower $\widetilde V$ is exactly the restricted
source tower, by compatibility at every $V_i$.
The equivariance just proved says exactly that the induced
homomorphism with this lift is $\alpha$.

Conversely an equivariant diagram giving $\alpha$ restricts on
function fields to all the above levels, since these are the
fixed fields of $N_i\cap\Delta_V$ and
$\alpha^{-1}N_i\cap\Delta_U$. Its restrictions at the geometric levels are separable,
since $K(X_i)$ is separable algebraic over $K_U$ and the
bottom embedding is separable. They induce the same maps on
geometric abelian quotients by equivariance. In fact the lift
already specifies the action on every pullback of a
multiplication cover of the target Jacobian. Lemma~\ref{lem:semilinear}
therefore identifies all its pullbacks with those already
constructed, proving uniqueness both upstairs and downstairs.

For a general open homomorphism, replace the target by the
cover for the image as at the outset. All equivariant diagrams
factor through this cover, since its field is fixed by the
image and normalization gives the factorization on curves.
Thus uniqueness descends as well. Conversely a generically
\'etale map induces an open homomorphism, by restriction to
a dense open where the map is finite \'etale and surjectivity
on fundamental groups from dense opens of normal curves. Choices
of lifts differ by target deck transformations, giving exactly
the stated conjugacy convention.

This completes the proofs of Theorems~\ref{thm:hom} and~\ref{thm:bir}.

\section{Solvable towers}\label{sec:solvable}

The proof also gives the following variants. For a profinite
group $\Pi$ write $\Pi^{\rm sol}$ for its maximal prosolvable
quotient. Call a field solvably closed if it admits no nontrivial
finite solvable Galois extension.

\begin{theorem}\label{thm:solvable}
\begin{enumerate}
\item In Theorem~\ref{thm:hom} the same bijection holds with
$\Pi_U^{\rm sol},\Pi_V^{\rm sol}$ in place of $\Pi_U,\Pi_V$,
using the corresponding maximal prosolvable \'etale towers
for the equivariant assertion.
\item Let $E_U/K_U$ and $E_V/K_V$ be possibly infinite Galois
extensions of global function fields with $E_U,E_V$ solvably
closed. For every continuous open homomorphism
\[
        \alpha:\Gal(E_U/K_U)\longrightarrow\Gal(E_V/K_V)
\]
there is a unique embedding $\iota:E_V\hookrightarrow E_U$
restricting to a separable embedding $K_V\hookrightarrow K_U$
and satisfying $\gamma\iota=\iota\alpha(\gamma)$ for all
$\gamma\in\Gal(E_U/K_U)$. In particular the analogue of
the bijection of Theorem~\ref{thm:bir} holds for maximal
prosolvable quotients.
\end{enumerate}
\end{theorem}

Yamaguchi \cite{Yam24,Yam0} studies geometrically
solvable quotients for affine and genus-zero curves.
In \cite[Propositions~2.4 and 2.6, Theorem~2.7]{Yam26}
he treats isomorphisms over the Galois
group of a finite field of certain geometrically metabelian
quotients of the tame fundamental group, excluding type
$(1,1)$. He recovers the curve up to twist and realizes
the prescribed map on the geometrically abelian quotient up
to geometric conjugacy. The argument uses point counts on
abelian covers and the reconstruction of the generalized
Abel image. In part~(1) we allow arbitrary open homomorphisms
and recover the map on the whole prosolvable \'etale tower.

Part (2) is the function field counterpart of the result for
number fields in \cite[Theorem~1.1]{OpenAI}. Solvably closed
top fields retain all finite solvable extensions at every
finite level. The proof uses this property at arbitrarily large
derived length. The injectivity argument in
Section~\ref{sec:descent} for absolute Galois groups uses the
stronger hypothesis that the top fields are separably closed.

\begin{proof}
At every connected finite level of the towers in question the
arithmetic group retains all finite solvable quotients of the
ordinary arithmetic fundamental group of that level. In (2),
if $L$ is a finite intermediate field and $M/L$ is finite
solvable Galois, then $ME_U/E_U$ is finite solvable Galois
for the source, and likewise for the target. It is therefore
trivial. In (1), take a finite solvable Galois \'etale cover
of a finite level. Its Galois closure over the bottom curve is
still solvable. Indeed, after passage to a finite Galois level
of the original tower dominating that level, one takes the
compositum of the finitely many conjugates, whose Galois group
over the dominating level is a subgroup of a product of
solvable groups. This proves the required stability, including
under replacement of the target by an open image.

In particular the full constant extensions are present. The
geometric groups at each level also retain all finite solvable
quotients. For example the kernel of the maximal prosolvable
quotient of the ordinary geometric group is characteristic, and
the arithmetic quotient by this kernel is an extension of a
procyclic group by a prosolvable group, hence prosolvable.
This gives the assertion in both cases. Consequently all the
geometric abelianizations used above are unchanged. The same
is true of first cohomology with finite order rank-one twists.
Indeed, on a finite coefficient lattice quotient a crossed
homomorphism with such a twist is encoded by a homomorphism
to the semidirect product of the additive coefficient module
by a finite cyclic group. This is solvable, so the cocycle
factors through the retained quotient. Passing to inverse limits
gives the comparison used in Proposition~\ref{prop:spectral}.
Arguments with inertia apply after inflation to the ordinary
fundamental groups.

For the intermediate degree subgroups the quotients by the
geometric groups are still the same copies of $\Z_p$.
In particular the restriction calculation
\eqref{eq:extendcocycle} applies inside the tower itself.
All auxiliary covers used before Section~\ref{sec:descent}
are obtained by successive constant and abelian covers.
For instance the cyclic cover from Raynaud can be defined
together with its deck action after a finite constant
extension. The inverse images of the auxiliary subgroups on
the source belong to its given tower by construction.
Thus the proof gives Corollary~\ref{cor:degree} and
Proposition~\ref{prop:allabel} on the stated towers at each
finite level where the respective genus assumptions hold.
Use Section~\ref{sec:descent} on these towers. The high genus
covers and the arbitrarily ramified covers used there can all
be taken Artin--Schreier or elementary abelian. The same
argument therefore gives existence and uniqueness of the
equivariant embeddings, and of the maps of curves in (1).
To apply (2) to the maximal prosolvable extension $K^{\rm sol}$
of a global function field $K$, observe that $K^{\rm sol}$ is
solvably closed. A finite solvable Galois extension would
descend, with its group action, to a finite solvable Galois
extension over some finite solvable Galois subfield $L/K$.
Indeed the equations for the finite algebra, the action and
the Galois isomorphism involve finitely many coefficients,
and connectedness descends. Its Galois closure over $K$ is
solvable by the compositum argument above, so the original
extension over $K^{\rm sol}$ is trivial.

Finally, an open homomorphism of full groups induces an open
homomorphism on maximal prosolvable quotients. Indeed the image
is the projection of an open subgroup, and the map factors by
the universal property. Applied to geometric maps, this gives
the forward directions of the stated bijections.
\end{proof}

\section*{AI use declaration}
OpenAI's ChatGPT contributed to the Kummer argument and the
comparison of twists in Sections~2--3, the characteristic
cycle and mixed moment arguments in Sections~4--5, the
extension of Goel's interpolation method and the use of
abelian covers in Sections~6--7, and the comparison at two
primes and descent in Sections~8--10. ChatGPT and Codex were
used in drafting and revising the text, checking arguments
and locating references.

\end{document}